\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{algorithm}
\usepackage[noend]{algpseudocode}
\usepackage{placeins}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[nameinlink]{cleveref}
\makeatletter
\def\theHALG@line{\thealgorithm.\arabic{ALG@line}}
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\vspace{.8em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.5em}}
\makeatother

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\crefname{algorithm}{Algorithm}{Algorithms}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\size}[1]{\lVert #1\rVert_\infty}
\title{Computing Core Allocations for Divisible Public Goods in Strongly Polynomial Time}
\author{Dominik Peters\\CNRS, Universit\'e Paris Dauphine--PSL \and Nisarg Shah\\University of Toronto}
\hypersetup{pdftitle={Computing Core Allocations for Divisible Public Goods in Strongly Polynomial Time},pdfauthor={Dominik Peters, Nisarg Shah}}
\begin{document}
\maketitle
\begin{abstract}
We study the computation of core allocations when voters with linear utilities pool their budgets to fund divisible public goods. An allocation maximizing Nash welfare weighted by the budgets is a Lindahl equilibrium allocation and belongs to the core, but it can be irrational. We compute a rational allocation in the exact core that also satisfies approximate weighted proportional fairness. The number of arithmetic operations is polynomial in the numbers of voters and projects and in $\log(1/\varepsilon)$, where $\varepsilon$ is the approximation tolerance. In particular, we obtain a strongly polynomial algorithm for computing an exact core allocation. As a warm-up, we give a simpler polynomial-time algorithm that rounds an approximate Nash allocation. Deciding whether a given allocation belongs to the core is strongly coNP-complete.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by various OpenAI models leading up to \mbox{GPT-6.3 Astra}. The existence of rational solutions in the core, despite the maximum Nash welfare solution (aka Lindahl equilibrium) being possibly irrational, was known to Peters, and this argument (\Cref{sec:existence}) was supplied to AI. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}

Suppose that voters pool their budgets to fund public projects. Each voter has a value for each unit of spending on each project and derives utility from all spending on the project, regardless of who paid for it. Which allocations of the pooled budget are acceptable to every coalition? An allocation is in the \emph{core} if no coalition could spend its own budget so that all its members would be at least as well off and at least one would be better off. The grand coalition's ability to deviate ensures Pareto efficiency.

\citet{Foley70} showed that Lindahl equilibrium allocations lie in the weak core, in which a coalition blocks only if all its members gain strictly. For divisible public goods with linear utilities and no funding caps, \citet{FGM16} showed that, when voters have equal budgets, the Lindahl equilibrium allocation is the one maximizing Nash welfare, and \citet{KP26} showed that, with arbitrary budgets, maximizing Nash welfare weighted by the budgets yields a Lindahl equilibrium allocation. We call such a maximizer a \emph{Nash allocation}. Nash allocations lie in the core; this was shown for equal budgets by \citet{KFMB17}, under dichotomous preferences by \citet{ABM20}, and for arbitrary budgets by \citet{GP26} and \citet{KP26}; \citet{KFMB17} also indicate the extension to weighted Nash welfare. Even with approval valuations and equal budgets, however, the Nash allocation can be unique and irrational \citep{AACKLP23,BBGPSS22,KP26}. \citet{KP26} also show that an approximately Nash-optimal allocation, which can be computed in polynomial time, lies in an approximate weak core. This raises a computational question. Given rational valuations and budgets, can we find an exact rational allocation in the core?

\subsection{Our Results}\label{sec:results}

Let $n$ be the number of voters, $m$ the number of projects, and $L_V$ and $L_B$ the total binary encoding lengths of the valuation matrix and of the budget vector, respectively. An allocation distributes the total budget over the projects; we write $\beta_i$ for the share of voter $i$ in the total budget and $u_i(y)$ for her utility under an allocation $y$. We first give a simple polynomial-time algorithm.

\begin{restatable}{theorem}{BitTheorem}\label{thm:bit}
A rational core allocation can be computed in time polynomial in $n,m,L_V,L_B$.
\end{restatable}

In particular, a rational core allocation always exists; \Cref{sec:existence} also gives a direct argument. The algorithm rounds an approximate Nash allocation to a rational point whose denominator it chooses, and the precision needed depends on that denominator. Its number of arithmetic operations grows with $L_V$ and $L_B$. Our main result removes this dependence.

\begin{restatable}{theorem}{StrongTheorem}\label{thm:strong}
A rational core allocation can be computed in strongly polynomial time. More generally, given a rational $\varepsilon\in(0,1]$, one can compute, using $\poly(n,m,\log(1/\varepsilon))$ arithmetic operations, a rational core allocation $x$ satisfying $(1+\varepsilon)$-approximate weighted proportional fairness:
\[
 \sum_i\beta_i\frac{u_i(y)}{u_i(x)}\le1+\varepsilon\qquad\text{for every allocation }y.
\]
\end{restatable}

That is, the number of arithmetic operations in the first statement is polynomial in $n$ and $m$. As in every bound of this paper, the rationals computed have bit length polynomial in the encoding length of the input, which in the second statement includes $\varepsilon$ (\Cref{sec:computation}). The first statement is the case $\varepsilon=1$ of the second. The algorithm also returns rational budget shares $d$ for which $x$ is a Nash allocation and $|d_i/\beta_i-1|\le\varepsilon/2$ for every $i$.

For $\varepsilon=0$, the condition is weighted proportional fairness in the sense of \citet{KMT98}, stated in terms of utilities. The maximum of the left side over all allocations $y$ is the PF value of $x$ (\Cref{sec:pf}). Since utilities are linear, it suffices to compare $x$ with spending the entire budget on a single project. By an observation of \citet{KP26}, $x$ and the prices $\beta_iv_{ij}/u_i(x)$ then form an approximate Lindahl equilibrium in which affordability and utility maximization hold exactly and profit maximization holds up to a factor $1+\varepsilon$. This notion differs from the one they use for projects with funding caps.

The algorithm uses the strongly polynomial algorithms for linear and convex quadratic programming of \citet{OAI}. It never compares quantities at the Nash utilities, which can be irrational.

Finally, one can find a core allocation efficiently even though verifying a proposed allocation is hard. \citet{MMT25} proved hardness for the weak core, and a small perturbation of their reduction gives the following result for the core.

\begin{restatable}{theorem}{HardnessTheorem}\label{thm:hard}
Deciding whether a given rational allocation belongs to the core is strongly $\mathrm{coNP}$-complete.
\end{restatable}

The hardness holds even when voters have equal budgets and the given allocation is Pareto efficient and funds a single project.

\subsection{Our Techniques}\label{sec:techniques}

\paragraph{A certificate depending on the denominator.} For an allocation $x$ with positive utilities, consider the weights $\beta_i/u_i(x)$, under which each voter's utility at $x$ is worth exactly her budget share, and let $P(x)$ be the largest weighted value of a project under these weights. The Nash allocations satisfy $P(x^*)=1$. We show that a rational allocation $x=p/q$ with $P(x)<1+1/(Cq)$ is in the core, for a number $C$ of polynomial bit length: by Cramer's rule, a block would give some member a gain of at least a fixed multiple of $1/q$, which would force $P(x)\ge1+1/(Cq)$. Rounding an approximate Nash allocation coordinatewise to denominator $q$ can increase $P$ by a constant multiple of $1/q$, which may exceed $1/(Cq)$. Simultaneous Diophantine approximation \citep{LLL82} chooses the denominator together with the numerators, so that the rounding error is a small fraction of $1/q$.

\paragraph{Certifying families of coalitions.} The strongly polynomial algorithm maintains positive utility demands $u$, positive weights $w$ in the polytope $\{w\ge0:V^\top w\le\mathbf1\}$, and a rational subspace $\mathcal L$ of $\mathbb R^N$ containing $\mathbf1$. Every coalition whose incidence vector lies outside $\mathcal L$ carries a certificate: a weight vector in the polytope under which the coalition's payments at $u$ exceed its budget share. Such a coalition cannot block, even weakly, an allocation whose utilities dominate $u$. For the remaining coalitions, the algorithm drives the payments $w_iu_i$ to the budget shares modulo $\mathcal L^\perp$, and it drives $w^\top u$ to the cost of $u$, the least spending that gives each voter $i$ utility at least $u_i$. Once both hold exactly, the weighted-welfare argument shows that an allocation attaining the cost of $u$ is in the core. Each step solves a convex quadratic program that corrects the payments. When the correction is too large, simultaneous Diophantine approximation yields an integer hyperplane such that every coalition whose incidence vector lies in $\mathcal L$ but off the hyperplane receives a certificate from one of two weight vectors, and intersecting $\mathcal L$ with the hyperplane removes a dimension. At most $n$ such reductions occur.

\paragraph{Budget scales.} Budgets may differ by arbitrarily large factors, so the algorithm introduces voters in decreasing order of budget, a group of comparable budgets at a time. The program for a group adds logarithmic terms for recently introduced voters, which the algorithm handles by a short ellipsoid computation followed by an exact quadratic program. A range of budgets containing no voters is crossed by quadratic corrections alone, without stepping through the range scale by scale.

\paragraph{Fresh bit bounds.} Repeated optimization could make the bit lengths of the carried data grow. The algorithm therefore periodically replaces its state by a vertex of a linear program over the original data. The stored certificates are kept as lists of vertices of the weight polytope and enter the new linear program through sign-preserving systems, so that, apart from a fixed reference point kept for each range of budgets, no long coefficient from earlier computations is carried forward.

\paragraph{Controlling proportional fairness.} The final payments are budget shares for which the output is exactly Nash optimal. Their relative deviation from the true budget shares is exponentially small in the number of projects, so adding $\lceil\log_2(2/\varepsilon)\rceil$ identical copies of a project gives the desired accuracy. Merging their funding back into the original project preserves utilities and every coalition's deviation opportunities.

\paragraph{Verification.} We increase the value of the project funded by the proposed allocation in the reduction of \citet{MMT26}. Any block in the perturbed instance then gives a block in the original instance in which every member gains strictly.

\subsection{Our Contributions}\label{sec:contributions}

Our algorithms use the Nash allocations only through their existence and the first-order conditions~\eqref{eq:nash}. The quantity $P(x)$ is the PF value of \citet{KP26}, which extends to unequal budgets the PF value of \citet{EKPS24}. The proof of a result of \citet{EKPS24} shows that a PF value of at most $\alpha$ implies membership in the $\alpha$-approximate core, and \citet{KP26} show the analog for the weak core with unequal budgets. Our certificate shows that a threshold depending on the denominator of a rational allocation gives the exact core. \citet{FMS18} similarly apply the ellipsoid method to a maximum of sums of utility ratios, separating with subgradients. The strongly polynomial algorithm relies on the linear and convex quadratic programming algorithms of \citet{OAI}, the basis reduction algorithm of \citet{LLL82}, and a sign-preserving lemma in the spirit of \citet{FT87}; in fair division, \citet{Goods} use Frank--Tardos rounding to preserve agents' comparisons of bundles of indivisible goods. \Cref{lem:signs} is a self-contained variant of an observation that follows from the work of \citet{FPS26}, who run the Frank--Tardos algorithm using only signs of short integer linear forms in the input. The algorithm itself is new: it certifies families of coalitions by reducing a subspace of incidence vectors, introduces voters by budget scale, and replaces its state by linear programs over the original data. The hardness of verification is due to \citet{MMT25} for the weak core; we transfer it to the core and observe that it is strong.

\subsection{Related Work}\label{sec:related}

\paragraph{Lindahl equilibrium and the core.} \citet{Foley70} related Lindahl equilibrium to the core of an economy with public goods. \citet{FGM16} proposed the core, in the sense of our weak core, as a fairness notion for participatory budgeting, characterized the Lindahl equilibrium for linear utilities by a convex program, and showed that an approximate Lindahl equilibrium, which may spend slightly more than the total budget, cannot be blocked in the sense of the weak core by a coalition whose budget is reduced by a small amount. \citet{KFMB17} showed that maximizing Nash welfare yields core allocations in a cache-sharing problem whose randomized allocations, with configurations as projects, form our model with equal budgets, and they remark that their notion of core and their algorithm extend to weighted tenants, with the algorithm maximizing weighted Nash welfare. \citet{GP26} study collective choice over lotteries, which is our model with alternatives as projects and incomes as budgets. They show that the payoffs of pseudo Lindahl equilibria are the payoffs of the weighted Nash bargaining set with the incomes as weights, which contains the weighted Nash bargaining solution, and that these payoffs lie in the pseudo core, which in our model is the core. \citet{KP26} study Lindahl equilibrium with and without funding caps. With caps, maximizing Nash welfare no longer yields a Lindahl equilibrium, and they show that approximate Lindahl equilibria can be computed to any desired accuracy. \citet{TZ25} relate Lindahl equilibria to equilibria of a dual Fisher market and show that, for continuous, monotone and concave utilities that are homogeneous of degree one, a Lindahl equilibrium maximizes Nash welfare weighted by the budgets.

\paragraph{The Nash rule.} \citet{BMS05} studied randomized collective choice under dichotomous preferences and a family of welfarist rules with the Nash rule as a leading example. \citet{ABM20} show that the Nash rule satisfies Core Fair Share, which in this setting is the core with equal budgets. \citet{AACKLP23} show that Nash rules based on positional scoring vectors other than plurality and veto, including $k$-approval for $2\le k\le m-2$, can have unique irrational outputs. \citet{BBGPSS22} give an approval example with an irrational output, and they advocate the Nash rule for donor coordination, where it is Pareto efficient, spends each agent's contribution only on projects she finds acceptable, and incentivizes agents to contribute their entire budgets.

\paragraph{Computing and verifying the core.} \citet{MMT25} study linear production games with non-transferable utilities, which include our model as the case of a single resource. The full version of their paper \citep{MMT26} shows that the weak core, in utility space, is a finite union of polytopes and that deciding membership in it is coNP-complete, and gives a cutting-plane method that returns points of an additively approximate weak core. \citet{PV26} study approximate core guarantees for divisible public goods with general concave utilities, where a coalition blocks only if all its members gain strictly, as in our weak core. They observe that a scaling reduction extends the hardness of verifying weak-core membership to the $\alpha$-approximate weak core for every fixed rational $\alpha>1$, so that, assuming $\mathrm{NP}\ne\mathrm{coNP}$, the natural solution relation of the approximate weak core is not in $\mathrm{FNP}$. \citet{MSW22} study auditing the core in participatory budgeting with indivisible projects, giving hardness results and a logarithmic approximation via linear programming. They also show hardness of approximate auditing for fractional committees with funding caps, when every deviating voter must gain a fixed positive amount. For two voters, \citet{Vazirani12} shows that two-player nonsymmetric bargaining games with linear constraints have rational solutions that can be computed in polynomial time. With zero disagreement utilities and bargaining weights equal to the budget shares, this computes the Nash utilities, and one linear program then gives a rational core allocation.

\paragraph{Exact and strongly polynomial computation.} \citet{Tardos86} gave a linear programming algorithm whose number of arithmetic operations is bounded in terms of the dimensions and the encoding length of the constraint matrix, independently of the objective and the right-hand side. \citet{FT87} used simultaneous Diophantine approximation to replace a vector by a short integer vector with the same signs on all integer linear forms of bounded coefficients, and \citet{Eis10} gives a tutorial treatment of this technique. \citet{OAI} give strongly polynomial algorithms for linear programming and for convex quadratic programming.
\section{Model and Preliminaries}\label{sec:model}

\subsection{Allocations and the Core}\label{sec:core}

There are $n$ voters, forming the set $N=\{1,\ldots,n\}$, and $m$ projects. Voter $i$ has budget $B_i>0$ and a vector $v_i\in\mathbb R^m_{\ge0}$ of values, at least one of which is positive. The $i$th row of the valuation matrix $V$ is $v_i^\top$. All inputs are rational, given by integer numerators and positive denominators. Each unit of a project costs one, and projects have no upper funding limits. We measure spending in units of the total budget, writing $\beta_i=B_i/\sum_{h\in N}B_h$ for the budget share of voter $i$ and $\beta(S)=\sum_{i\in S}\beta_i$ for $S\subseteq N$. Multiplying a normalized allocation by the total budget recovers an allocation in the original units.

For $y\in\mathbb R^m_{\ge0}$, voter $i$ receives utility $u_i(y)=v_i^\top y$. Write $\Delta_d=\{x\in\mathbb R^d_{\ge0}:\mathbf1^\top x=1\}$. An \emph{allocation} is a point $x\in\Delta_m$. A nonempty coalition $S\subseteq N$ \emph{blocks} $x$ if some $y\in\mathbb R^m_{\ge0}$ with $\mathbf1^\top y\le\beta(S)$ satisfies $u_i(y)\ge u_i(x)$ for all $i\in S$ and $u_h(y)>u_h(x)$ for some $h\in S$. The \emph{core} consists of the allocations that no coalition blocks. In the \emph{weak core}, a coalition blocks only if all its members gain strictly. Requiring full spending loses no core allocation, since the grand coalition could spend any surplus on a project of positive value.

\subsection{Nash Allocations and Lindahl Equilibrium}\label{sec:nash}

A \emph{Nash allocation} is a maximizer $x^*$ of the weighted Nash welfare $\sum_{i\in N}\beta_i\log u_i(x)$ over $\Delta_m$, where $\log0=-\infty$. Spending equally on all projects gives every voter positive utility, so a Nash allocation exists and gives every voter positive utility. The objective is strictly concave in the utility vector, so the \emph{Nash utilities} $u^*=Vx^*$ do not depend on the choice of the Nash allocation. The \emph{Nash weights} are $w^*_i=\beta_i/u^*_i$. For weights $w\in\mathbb R^n_{\ge0}$, the \emph{weighted value} of project $j$ is $(V^\top w)_j=\sum_{i\in N}w_iv_{ij}$. The derivative of the weighted Nash welfare at $x^*$ in the direction of the vertex $e_j$ of $\Delta_m$ equals $\sum_{i\in N}\beta_i(v_{ij}-u^*_i)/u^*_i=(V^\top w^*)_j-1$ and is nonpositive. Together with the definition of $w^*$, this gives
\begin{equation}\label{eq:nash}
 V^\top w^*\le\mathbf 1,\qquad w^*_iu^*_i=\beta_i\quad(i\in N).
\end{equation}

Every allocation $x$ satisfies $\sum_{i\in N}w^*_iu_i(x)=\sum_jx_j(V^\top w^*)_j\le1=\sum_{i\in N}w^*_iu^*_i$. Thus every Nash allocation maximizes the weighted welfare $\sum_{i\in N}w^*_iu_i$ over $\Delta_m$, and every project it funds has weighted value one. This is the public-goods analog of the observation of \citet{Negishi60} that a competitive equilibrium maximizes a weighted sum of utilities with weights inversely proportional to the marginal utilities of income; here voter $i$ obtains utility $u^*_i/\beta_i=1/w^*_i$ per unit of budget.

The Nash allocations are Lindahl equilibrium allocations \citep{FGM16,KP26}, with personalized prices $p_{ij}=w^*_iv_{ij}$ per unit of project $j$ for voter $i$. These prices give voter $i$ utility $1/w^*_i$ per unit of spending on every project she values, so $w^*_i$ is her price per unit of utility, and a Nash allocation costs her exactly her budget share $w^*_iu^*_i=\beta_i$. The personalized prices of project $j$ add up to its weighted value $(V^\top w^*)_j$, which by~\eqref{eq:nash} is at most its cost, with equality whenever a Nash allocation funds project $j$.

The conditions~\eqref{eq:nash} certify that every Nash allocation $x^*$ belongs to the core; this is the standard argument for the stability of Lindahl equilibrium \citep{Foley70,KFMB17,GP26,KP26}. Let $S$ be a nonempty coalition and let $y\in\mathbb R^m_{\ge0}$ satisfy $\mathbf1^\top y\le\beta(S)$. Since values and weights are nonnegative, $\sum_{i\in S}w^*_iu_i(y)\le(w^*)^\top Vy\le\mathbf1^\top y\le\beta(S)=\sum_{i\in S}w^*_iu^*_i$. A block would make the left side strictly larger than the right side, since every $w^*_i$ is positive.

\subsection{Computational Model}\label{sec:computation}

We count arithmetic operations and comparisons on rationals. In every bound below, the rationals computed by our algorithms have bit length polynomial in the binary encoding length of the input. Following \citet{GLS88}, an algorithm runs in \emph{strongly polynomial time} if, in addition, its number of operations is polynomial in $n$ and $m$ alone.

\subsection{Rational Core Allocations Exist}\label{sec:existence}

A rational core allocation exists, even though the Nash allocations can be irrational. Fix a nonempty coalition $S$ and a voter $h\in S$. The allocations that $S$ blocks with $h$ gaining strictly form the projection onto the first factor of the set of pairs $(x,y)\in\Delta_m\times\mathbb R^m_{\ge0}$ with $\mathbf1^\top y\le\beta(S)$, $u_i(y)\ge u_i(x)$ for all $i\in S$, and $u_h(y)>u_h(x)$. This set is described by a rational linear system with one strict inequality, and Fourier--Motzkin elimination of $y$ describes its projection by finitely many rational linear inequalities, some possibly strict. Let $\mathcal H$ be the finite set of rational affine functions on $\mathbb R^m$ that appear in these descriptions over all pairs $(S,h)$, together with the coordinate functions and $\mathbf1^\top x-1$. A \emph{cell} is a nonempty set of points at which every function in $\mathcal H$ has a prescribed sign. Each projection, and $\Delta_m$, is a union of cells, so the core is a union of cells. A cell is relatively open in the rational affine subspace defined by the functions in $\mathcal H$ that vanish on it, and rational points are dense in that subspace, so every cell contains a rational point. The core is nonempty, since it contains the Nash allocations, and therefore contains a rational allocation.

\section{A Weakly Polynomial Time Algorithm}\label{sec:weak}

This section proves \Cref{thm:bit}. We measure how far an allocation is from satisfying the conditions~\eqref{eq:nash} (\Cref{sec:pf}), show that a rational allocation $p/q$ is in the core once this distance is below a threshold proportional to $1/q$ (\Cref{sec:certificate}), and find such an allocation by approximating a Nash allocation and rounding it by simultaneous Diophantine approximation (\Cref{sec:rounding}).

\BitTheorem*

\subsection{The PF Value}\label{sec:pf}

For $x\in\Delta_m$ with $u_i(x)>0$ for all $i\in N$, let $w(x)$ be the weights $w_i(x)=\beta_i/u_i(x)$, so that $w(x^*)=w^*$ for every Nash allocation $x^*$. Following \citet{EKPS24} and \citet{KP26}, the \emph{PF value} of $x$ is the largest weighted value of a project under these weights:
\[
 P(x)=\max_{1\le j\le m}(V^\top w(x))_j=\max_{1\le j\le m}\sum_{i\in N}\frac{\beta_iv_{ij}}{u_i(x)}.
\]
By~\eqref{eq:nash}, $P(x^*)\le1$. Moreover, $P(x^*)\ge\sum_jx^*_j(V^\top w^*)_j=\sum_{i\in N}w^*_iu^*_i=1$, so $P(x^*)=1$. Multiplying a row $v_i$ by a positive number multiplies $u_i$ by the same number and changes neither $P$, nor the core, nor the Nash allocations.

\subsection{A Certificate Depending on the Denominator}\label{sec:certificate}

Multiply each row of $V$ by the product of the denominators of its entries, which makes $V$ integral. Let $\bar v_i=\max_jv_{ij}$ and $\bar v=\max_i\bar v_i$, which are positive integers. Let $D$ be the product of the denominators of the budget shares $\beta_i$, and put
\[
 \beta_{\min}=\min_{i\in N}\beta_i,\qquad H=(m\bar v)^m,\qquad C=\bar vDH/\beta_{\min}.
\]
These numbers have bit length polynomial in the input length.

\begin{lemma}\label{lem:certificate}
Let $p\in\mathbb Z^m$ and $q\in\mathbb Z_{>0}$ be such that $x=p/q\in\Delta_m$ and $u_i(x)>0$ for all $i\in N$. If $P(x)<1+1/(Cq)$, then $x$ belongs to the core.
\end{lemma}

\begin{proof}
Suppose that a coalition $S$ blocks $x$ with voter $h\in S$ gaining strictly. Then the polytope of deviations $y\in\mathbb R^m_{\ge0}$ with $\mathbf1^\top y\le\beta(S)$ and $v_i^\top y\ge v_i^\top x$ for all $i\in S$ is nonempty and bounded, and $v_h^\top y$ attains its maximum over it at a vertex $y$ with $v_h^\top y>v_h^\top x$. Let $A$ be a matrix formed by $m$ linearly independent constraint rows that are tight at $y$. Its entries are integers of magnitude at most $\bar v$, so $|\det A|\le m!\,\bar v^m\le H$. The right-hand sides $0$, $\beta(S)$ and $v_i^\top x$ are integer multiples of $1/(Dq)$. By Cramer's rule, every coordinate of $y$ is an integer multiple of $1/(Dq|\det A|)$, and hence so are $v_h^\top y$ and $v_h^\top x$. Therefore $u_h(y)-u_h(x)\ge1/(DqH)$. Since values are nonnegative, $\mathbf1^\top y\le\beta(S)$, $u_i(y)\ge u_i(x)$ for all $i\in S$, and $u_h(x)\le\bar v$,
\[
 \beta(S)P(x)\ \ge\ \sum_jy_j\sum_{i\in S}\frac{\beta_iv_{ij}}{u_i(x)}\ =\ \sum_{i\in S}\beta_i\frac{u_i(y)}{u_i(x)}\ \ge\ \beta(S)+\frac{\beta_{\min}}{\bar vDqH}.
\]
Dividing by $\beta(S)\le1$ gives $P(x)\ge1+1/(Cq)$, a contradiction.
\end{proof}

\subsection{Approximating and Rounding}\label{sec:rounding}

Rounding each coordinate to the nearest multiple of $1/q$ can change $u_i$ by up to $m\bar v_i/(2q)$, and the resulting change in $P$ need not be below $1/(Cq)$. We therefore choose the denominator together with the numerators.

\begin{proposition}[{\citet{LLL82}}]\label{prop:dioph}
There is an algorithm that, given a rational vector $s\in\mathbb Q^d$ and a rational $\eta\in(0,1)$, computes integers $q$ and $p\in\mathbb Z^d$ with
\[
 1\le q\le 2^{d(d+1)}\eta^{-d},\qquad \|qs-p\|_\infty\le\eta,
\]
in time polynomial in the encoding length of $(s,\eta)$.
\end{proposition}

\citet{LLL82} give the bound $q\le2^{d(d+1)/4}\eta^{-d}$, which implies the one stated, and \citet{Schrijver86} gives a textbook treatment. Take $\eta=\beta_{\min}/(64mC)$, let $Q=\lceil2^{m(m+1)}\eta^{-m}\rceil$, so that \Cref{prop:dioph} in dimension $m$ returns $q\le Q$, and put $\gamma=1/(4CQ)$. These numbers are computed before any approximation of a Nash allocation.

\paragraph{Approximating a Nash allocation.} If $m=1$, the only allocation is the Nash allocation, which is in the core. Assume $m\ge2$, and let $K$ be the set of $s\in\Delta_m$ with $u_i(s)>0$ for all $i\in N$ and $P(s)\le1+\gamma$. Every $s\in K$ satisfies the linear inequalities $u_i(s)\ge\beta_i\bar v_i/(1+\gamma)$ for $i\in N$, since $P(s)\ge\beta_iv_{ij}/u_i(s)$ for every $j$. On the region where all utilities are positive, each weighted value $s\mapsto\sum_{i\in N}\beta_iv_{ij}/u_i(s)$ is convex, so $K$ is convex. We find a point of $K$ by the central-cut ellipsoid method with rational rounding of the centers \citep{GLS88}, in the coordinates $(s_1,\ldots,s_{m-1})$ with $s_m=1-\sum_{j<m}s_j$; for $m=2$ we use bisection on $s_1$ with the same oracle, and the argument below applies with lengths in place of volumes. The method maintains ellipsoids containing $K$, whose volumes decrease geometrically, and queries a separation oracle at the centers, which are rational of polynomial bit length. We answer each query exactly and stop as soon as a query point lies in $K$; exact answers are valid answers of the weak separation oracle assumed by \citet{GLS88}. At a query point $s$, we first test the constraints of $\Delta_m$ and the linear inequalities above, and return a violated one if there is one. Otherwise all utilities at $s$ are positive, and if $P(s)>1+\gamma$, the gradient inequality of a weighted value exceeding $1+\gamma$ at $s$ separates $s$ from $K$, by convexity. These separating inequalities are rational of polynomial bit length. If $y=(1-\theta)x^*+\theta z$ with $\theta=\gamma/(1+\gamma)$ and $z\in\Delta_m$, then $u_i(y)\ge(1-\theta)u^*_i$ for all $i$, so $P(y)\le P(x^*)/(1-\theta)=1+\gamma$. Thus $K$ contains $(1-\theta)x^*+\theta\Delta_m$. In the coordinates of the first $m-1$ projects, $\Delta_m$ contains the ball of radius $1/m^2$ about its barycenter, since the distances from the barycenter to the facets are $1/m$ and $1/(m\sqrt{m-1})$. Hence $K$ contains a ball of radius $\theta/m^2$, and $K$ lies in the unit cube, which lies in a ball of radius $\sqrt m$. Some query point therefore lies in $K$ after a number of iterations polynomial in $m$ and $\log(m^{5/2}/\theta)$, which is polynomial in the input length. Let $s$ be this point.

\paragraph{Rounding.} Apply \Cref{prop:dioph} to $s$ and $\eta$, obtaining $q\le Q$ and $p$. Each $p_j$ is nonnegative, since $p_j\ge qs_j-\eta>-1$. The integer $\sum_jp_j$ differs from $q\sum_js_j=q$ by at most $m\eta<1$, so $\sum_jp_j=q$ and $x=p/q\in\Delta_m$. Since $P(s)\le2$, we have $u_i(s)\ge\beta_i\bar v_i/2$ for all $i$. Rounding changes $u_i$ by at most $\sum_jv_{ij}|x_j-s_j|\le m\bar v_i\eta/q$, which is a fraction at most $\tau=2m\eta/(\beta_{\min}q)=1/(32Cq)\le1/2$ of $u_i(s)$. In particular $u_i(x)\ge(1-\tau)u_i(s)>0$ for all $i$, and
\[
 P(x)\le\frac{P(s)}{1-\tau}\le P(s)(1+2\tau)\le P(s)+4\tau\le1+\frac1{4CQ}+\frac{8m\eta}{\beta_{\min}q}=1+\frac1{4CQ}+\frac1{8Cq}<1+\frac1{Cq},
\]
where the last inequality uses $q\le Q$. By \Cref{lem:certificate}, $x$ is in the core.

\begin{algorithm}[htbp]
\caption{A polynomial-time algorithm for a rational core allocation}\label{alg:weak}
\begin{algorithmic}[1]
\Require budgets $B$ and valuations $V$
\Ensure a rational core allocation $x$
\Statex
\Statex \textbf{Stage 1: Normalize} (\Cref{sec:certificate})
\State Compute the budget shares $\beta$ and make each row of $V$ integral; compute $\bar v$, $D$, $\beta_{\min}$, $H$, $C$, $\eta$, $Q$ and $\gamma$.
\State If $m=1$, return the unique allocation.
\Statex
\Statex \textbf{Stage 2: Approximate a Nash allocation} (\Cref{sec:rounding})
\State Run the central-cut ellipsoid method on $K$ until a center $s$ with $P(s)\le1+\gamma$ is found.
\Statex
\Statex \textbf{Stage 3: Round} (\Cref{sec:rounding})
\State Apply \Cref{prop:dioph} to $s$ and $\eta$, obtaining $q$ and $p$, and return $x=p/q$.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:bit}]
\Cref{alg:weak} returns a core allocation by the analysis above. Stage~1 computes numbers of polynomial bit length, Stage~2 runs the ellipsoid method for polynomially many iterations with exact separation at query points of polynomial bit length, and Stage~3 runs in polynomial time by \Cref{prop:dioph}.
\end{proof}

\section{A Strongly Polynomial Time Algorithm}\label{sec:strong}

\StrongTheorem*

This section proves \Cref{thm:strong}. \Cref{sec:tools} collects the tools, \Cref{sec:strategy} describes the invariant maintained by the algorithm and its overall strategy, \Cref{sec:conventions,sec:correction} develop the basic correction step, \Cref{sec:buckets,sec:logs,sec:empty,sec:replace} give the two main loops and the replacement of states, and \Cref{sec:schedule,sec:bits} specify when the loops are used and control bit lengths. \Cref{sec:nearby} completes the proof by bounding the change in budget shares and the PF value. Every norm, threshold and loop count below is chosen for the proof of polynomiality; they are far too large for a practical implementation.

\subsection{Tools}\label{sec:tools}

Call two vectors of the same dimension \emph{$K$-equivalent} if every integer linear form with coefficient $\ell_1$-norm at most $K$ has the same sign on both, including zero.

\begin{lemma}\label{lem:signs}
Let $d\ge1$ and $K\ge1$ be integers and $z\in\mathbb Q^d$. One can construct a homogeneous rational linear system of equalities, weak inequalities and strict inequalities whose solution set, the \emph{sign-preserving region} $C(z,K)$, contains $z$ and consists of vectors that are $K$-equivalent to $z$. The number of operations and the total encoding length of the system are bounded by fixed computable polynomials in $d$ and $\log(2K)$.
\end{lemma}

\begin{proof}
We construct short integer vectors $p_1,\ldots,p_s$ and, implicitly, positive numbers $a_1,\ldots,a_s$ with $z=\sum_ja_jp_j$ and rapidly decreasing tails. Let $Q=\lceil2^{d(d+1)}(8K)^d\rceil$ be the bound of \Cref{prop:dioph} in dimension $d$ with $\eta=1/(8K)$. Start with the residual $r=z$. While $r\ne0$, let $i$ be the smallest index with $|r_i|=\|r\|_\infty$, let $M=|r_i|$, and let $\sigma\in\{1,-1\}$ be the sign of $r_i$. We seek an integer $q\ge1$ and $p\in\mathbb Z^d$ with
\begin{equation}\label{eq:compression-error}
 \left\|q\frac{r}{M}-p\right\|_\infty<\frac1{2K}.
\end{equation}
By bisection, compute dyadic numbers within $1/(8KQ)$ of the coordinates of $r/M$, keeping the coordinates equal to $0$ or $\pm1$ exact; comparing $r_j/M$ with a dyadic number $\omega$ amounts to the sign of $r_j-\omega\sigma r_i$. Apply \Cref{prop:dioph} to this dyadic vector with $\eta=1/(8K)$. The resulting $q\le Q$ and $p$ satisfy~\eqref{eq:compression-error}, since replacing the dyadic vector by $r/M$ changes $\|q\cdot r/M-p\|_\infty$ by at most $q/(8KQ)\le1/(8K)$, and $1/(8K)+1/(8K)<1/(2K)$. The encoding lengths of $q$ and $p$ and the number of operations in this step are polynomial in $d$ and $\log(2K)$.

Record $p$ as the next vector $p_j$, let $a_j=M/q$, and replace $r$ by $r-a_jp_j$. By~\eqref{eq:compression-error}, the new residual has maximum norm less than $a_j/(2K)$. Its $i$th coordinate is zero, because~\eqref{eq:compression-error} and $r_i/M=\sigma$ force $p_i=\sigma q$, and every coordinate that was zero stays zero, because~\eqref{eq:compression-error} forces the corresponding coordinate of $p$ to be zero. Hence the procedure stops after at most $d$ rounds. Since $a_j=\sigma r_i/q$, each update multiplies the residual by the matrix $I-(\sigma/q)p_j\mathbf e_i^\top$, where $\mathbf e_i$ is the $i$th unit vector. Every residual is therefore the image of $z$ under a product of at most $d$ such matrices, and each comparison, the sign of a rational linear form in the current residual, is the sign of a rational linear form in $z$. Keeping one common denominator for each factor shows that these products, and hence these linear forms, have encoding length polynomial in $d$ and $\log(2K)$. The numbers $a_j$ themselves are never computed.

If no vector was recorded, then $z=0$, and we return the system $z'=0$. Otherwise, consider the following system in $z'\in\mathbb R^d$ and auxiliary variables $a'_1,\ldots,a'_s$:
\[
 z'=\sum_{j=1}^sa'_jp_j,\qquad a'_j>0,\qquad
 \Bigl\|\sum_{h>j}a'_hp_h\Bigr\|_\infty\le\frac{a'_j}{2K}\quad(1\le j\le s).
\]
Each maximum-norm bound is a pair of linear inequalities in each coordinate. The pair $(z,a)$ satisfies the system, since $\sum_{h>j}a_hp_h$ is the residual after round $j$. Let $c\in\mathbb Z^d$ with $\|c\|_1\le K$. If $c^\top p_j=0$ for all $j$, then $c^\top z'=0$ for every solution. Otherwise, let $j$ be the first index with $c^\top p_j\ne0$. Then $|a'_jc^\top p_j|\ge a'_j$ and $|c^\top\sum_{h>j}a'_hp_h|\le\|c\|_1a'_j/(2K)\le a'_j/2$, so $c^\top z'$ has the sign of $c^\top p_j$ for every solution. Hence every solution $z'$ is $K$-equivalent to $z$.

To eliminate the auxiliary variables, let $i_1,\ldots,i_s$ be the coordinates selected in the successive rounds. The $s\times s$ submatrix of the matrix with columns $p_1,\ldots,p_s$ in rows $i_1,\ldots,i_s$ is lower triangular with nonzero diagonal, since $p_j$ has entry $\pm q\ne0$ in row $i_j$, where $q$ is the integer found in round $j$, and entry zero in the rows $i_h$ with $h<j$. Its inverse expresses each $a'_j$ as a rational linear form in $z'$, and substituting these forms into all rows gives a homogeneous system in $z'$ alone, consisting of equalities, weak inequalities and strict inequalities. The entries of the vectors $p_j$ are at most $Q+1$ in magnitude, and every minor of order at most $d$ of the matrix with columns $p_1,\ldots,p_s$ is at most $d!(Q+1)^d$ in magnitude. By Cramer's rule, the encoding length of the system is bounded by a polynomial in $d$ and $\log(2K)$ that does not depend on $z$.
\end{proof}

The construction uses $z$ only through the signs of rational linear forms whose encoding length is polynomial in $d$ and $\log(2K)$. \citet{FPS26} run the Frank--Tardos algorithm using only signs of short integer linear forms in the input reals, with additions carried out symbolically. Recording these signs along one execution, for the vector with coordinates $2^jz_i$ with $0\le j\le\lfloor\log_2K\rfloor$, gives a short region with the guarantee of \Cref{lem:signs}; the proof above is self-contained. Replacing every strict inequality of the system by the corresponding weak inequality gives the closure of $C(z,K)$: for any point $z'$ of the weakened system and $\lambda\in(0,1]$, the point $(1-\lambda)z'+\lambda z$ satisfies all rows of the original system, and it tends to $z'$ as $\lambda\to0$. Consequently, $c^\top z\ge0$ implies $c^\top z'\ge0$ for every integer vector $c$ with $\|c\|_1\le K$ and every point $z'$ of the weakened system.

We use ordinary polynomial-time linear programming \citep{GLS88,Schrijver86}, which finds an optimal basic solution of a rational linear program whose feasible region is a nonempty polytope, in time polynomial in its encoding length, and the following properties of the algorithms of \citet{OAI}.

\begin{proposition}[{\citet{OAI}}]\label{prop:lp}
There is an algorithm that, given a linear program, or a program minimizing a convex quadratic function subject to linear constraints, with rational data, returns an optimal solution together with optimal multipliers, or certifies that the program is infeasible or that its objective is unbounded. Its number of arithmetic operations is polynomial in the numbers of variables and constraints, and every rational it computes has bit length polynomial in the encoding length of the program.
\end{proposition}

In particular, the algorithm of \Cref{prop:lp} decides the feasibility of an explicit rational linear system, returns a feasible point, and computes the optimal value of a feasible bounded linear program. It need not return a vertex. When we need a vertex of a nonempty polytope, we minimize the coordinates one at a time, each time fixing the coordinate at its minimum value; this takes $d$ calls in dimension $d$ and returns the lexicographically smallest point, which is a vertex.

\begin{lemma}\label{lem:face}
Let $\mathcal P\subseteq\mathbb R^d$ be a nonempty polytope given by an explicit system of rational linear inequalities, and let $w\in\mathcal P$ be rational. One can compute at most $d+1$ vertices $w^1,\ldots,w^k$ of $\mathcal P$ and positive rationals $\alpha_1,\ldots,\alpha_k$ summing to one with $w=\sum_a\alpha_aw^a$. The number of arithmetic operations is polynomial in $d$ and the number of inequalities, and every rational computed has bit length polynomial in the encoding lengths of the system and of $w$.
\end{lemma}

\begin{proof}
Start with $\bar w=w$. Find the inequalities of $\mathcal P$ that are tight at $\bar w$; setting them to equality defines the minimal face containing $\bar w$. Find a vertex $\hat w$ of this face as above and record it. If $\bar w=\hat w$, stop. Otherwise follow the ray $\hat w+\gamma(\bar w-\hat w)$, $\gamma\ge1$, until it leaves the face. For each row $g^\top w\le g_0$ of $\mathcal P$ with $g^\top(\bar w-\hat w)>0$, the ray reaches the row at
\[
 \gamma=\frac{g_0-g^\top\hat w}{g^\top(\bar w-\hat w)}.
\]
Such a row exists because $\mathcal P$ is bounded, and the smallest ratio exceeds one because $\bar w$ lies in the relative interior of its face. Among the rows attaining the smallest ratio, choose the one of smallest index, and let $w'$ be the point where the ray reaches it. Then $\bar w=(1-1/\gamma)\hat w+(1/\gamma)w'$, and the minimal face containing $w'$ has smaller dimension than the one containing $\bar w$. Replace $\bar w$ by $w'$ and repeat. The dimension starts at most $d$ and decreases at every step, so at most $d+1$ vertices are recorded. A recorded vertex $\hat w$ does not lie in the minimal face $F'$ containing the next point $w'$, since otherwise $\bar w$, a convex combination of $\hat w$ and $w'$ with positive coefficients, would lie in the proper face $F'$ of its minimal face. Hence $\hat w$ lies outside the affine hull of $F'$, which contains all later vertices, and the recorded vertices are affinely independent. Multiplying out the convex combinations gives $w=\sum_a\alpha_aw^a$ with positive coefficients summing to one, and by affine independence these coefficients form the unique solution of the linear system $\sum_a\alpha_aw^a=w$, $\sum_a\alpha_a=1$. By Cramer's rule, each vertex has bit length polynomial in the encoding length of the system, and the coefficients have bit length polynomial in the encoding lengths of the system and of $w$. Each intermediate point equals $(w-\sum_{a\le h}\alpha_aw^a)/(1-\sum_{a\le h}\alpha_a)$, where $w^1,\ldots,w^h$ are the vertices recorded before it, so it also has polynomial bit length.
\end{proof}

\subsection{Strategy}\label{sec:strategy}

Throughout this section, scale each row of $V$ so that its largest entry is one; this changes neither the core nor the Nash allocations. The algorithm adds voters in nonincreasing order of budget share. On the current prefix $N_0\subseteq N$ of this order, let $V_{N_0}$ consist of the rows of $V$ indexed by $N_0$, and let
\[
 \mathcal W=\{w\in\mathbb R^{N_0}_{\ge0}:V_{N_0}^\top w\le\mathbf1\},\qquad
 \cost(u)=\min\{\mathbf1^\top x:x\ge0,\ V_{N_0}x\ge u\}=\max_{w\in\mathcal W}w^\top u,
\]
where the second equality is linear programming duality. The formula applies to signed demands $u$. Every $w\in\mathcal W$ has entries at most one, and extending $w$ by zeros to new voters keeps it in the weight polytope of the larger prefix. We write $\odot$ for entrywise products and divide vectors entrywise. A \emph{state} consists of positive utility demands $u\in\mathbb R^{N_0}$ and positive weights $w\in\mathcal W$. Put
\[
 d=w\odot u,\qquad D=\diag(d),\qquad \tau=\cost(u)-w^\top u.
\]
As in \Cref{sec:nash}, $w_i$ is voter $i$'s price per unit of utility, and we call $d_i$ her \emph{payment}. We need neither $\cost(u)=\beta(N_0)$ nor $d=\beta_{N_0}$ during the computation.

We maintain a rational subspace $\mathcal L\subseteq\mathbb R^{N_0}$ containing $\mathbf1$. A coalition is identified with its incidence vector $\chi\in\{0,1\}^{N_0}$. For each $\chi\notin\mathcal L$ we retain a \emph{certificate}
\begin{equation}\label{eq:cert}
 \chi^\top(p\odot u-\beta)>0\qquad\text{for some }p\in\mathcal W,
\end{equation}
where the weight vector $p$ may depend on $\chi$. All certificates have positive margins. The goal on the remaining coalitions is
\begin{equation}\label{eq:goal}
 \cost(u)=w^\top u,\qquad d-\beta\in\mathcal L^\perp.
\end{equation}
On the full instance, \eqref{eq:goal} and $\mathbf1\in\mathcal L$ give $\cost(u)=\mathbf1^\top d=\mathbf1^\top\beta=1$. The algorithm returns an allocation $x$ attaining $\cost(u)$, whose utilities dominate $u$. Under every $p\in\mathcal W$, a deviation by a coalition $\chi$ gives the members of $\chi$ a weighted utility of at most $\beta^\top\chi$. For $\chi\notin\mathcal L$, this contradicts~\eqref{eq:cert} even for a weak improvement. For $\chi\in\mathcal L$, positivity of $w$ and~\eqref{eq:goal} rule out a block: if $y$ were a block, then
\[
 \beta^\top\chi=\sum_{i:\chi_i=1}w_iu_i
 <\sum_{i:\chi_i=1}w_i(Vy)_i
 \le w^\top Vy\le\mathbf1^\top y\le\beta^\top\chi .
\]

A \emph{reduction} intersects $\mathcal L$ with the kernel of a cut vector, shortens its description as in \Cref{sec:conventions}, and records the two weight vectors that witness the cut. Initially $\mathcal L$ is the whole space. New voters extend $\mathcal L$ by free coordinates. The total number of reductions is at most $n$. The main steps are as follows.
\begin{enumerate}
\item At a budget scale $s$, introduce the voters whose shares lie between $s/H$ and $s$, where $H$ is a large power of two with polynomially many bits. Correct large coordinates by a quadratic objective, and use logarithms only for voters near this scale. If the correction is too large, two weight vectors certify opposite sides of a hyperplane, and we reduce $\mathcal L$.
\item When the next budget is much smaller, use a quadratic objective alone. One correction either solves the current projected equations, makes enough progress to introduce the next group, or gives another reduction. This avoids traversing arbitrarily many scales.
\item A separate reduction using weight vectors on the same face permits us to replace a state by one with a fresh bit bound. This step matters even if all budgets are equal.
\end{enumerate}

\paragraph{Why a correction can yield a certificate.} Suppose that the old payment vector is $d$ and we want to correct its error on $\mathcal L$. Write $a$ for a change in demands measured in units of the old weights. The best supporting weight vector at the new demands may differ from the old one. The quadratic penalty makes the corresponding change in payments, measured at the old demands, point in the direction opposite to the remaining error. Using twice as much of that change in weights gives a certificate on the other side. This argument would fail if the product of the two changes were as large as the signal; equation~\eqref{eq:energy} controls that product. Near termination we need an estimate proportional to an arbitrarily small signal, so we use a projected quadratic penalty there.

\paragraph{How the budget dependence is removed.} Preserving every blocking comparison under a single change of the budget vector can require coefficients depending on $V$. Instead we preserve only comparisons against the vertices of the weight polytope used by the algorithm. The signs at a replacement have short test vectors, namely incidence vectors with at most one extra scalar coordinate. The entries to which these tests are applied may still involve long rationals. During the rest of the algorithm, strict margins let us account for the entire budget of the voters still to come.

\subsection{Linear Algebra and Conventions}\label{sec:conventions}

We write $\size{\cdot}$ for the maximum norm and use it unless indicated otherwise. For any active coordinate set on which $\mathcal L$ is being used, let $\Pi=\Pi_D$ be the projection onto $D\mathcal L$ along $\mathcal L^\perp$. In particular,
\[
 e=\Pi(d-\beta),\qquad \chi^\top e=\chi^\top(d-\beta)\quad(\chi\in\mathcal L).
\]
When $\mathcal L$ splits off free coordinates, the projection is block diagonal, and we use the same notation on the remaining block. For another diagonal matrix $D'$ we have $\Pi_{D'}\Pi_D=\Pi_{D'}$, and for a smaller subspace $\mathcal L'$ we have $\Pi_{D',\mathcal L'}\Pi_{D,\mathcal L}=\Pi_{D',\mathcal L'}$.

We use the following constants. All exponents used as loop lengths below are polynomial in the dimensions. Write $\hat n=n+m+2$ and put
\[
 \Lambda=2^{(1000\hat n)^8},\quad \kappa_0=10^4\hat n^2,\quad
 M=\Lambda^{100\kappa_0},\quad H=\Lambda^{1000\kappa_0},\quad
 F=H^{1000\hat n^2},\quad J=F^{1000\hat n}.
\]
The relative multiplier tolerance at a budget scale is $\varphi=J^{-20000}$. These constants, and the symbols $D$ and $\tau$ below, are unrelated to those of \Cref{sec:weak}. Powers of $\Lambda$ display slack in estimates. In particular, $n$ and the losses in the linear algebra below are less than $\Lambda^{1/100}$, and so are $\log_2J$ and $10^7\hat n^4\log_2J$.

\paragraph{Short subspaces.} After intersecting $\mathcal L$ with an integer hyperplane, we replace the intersection by a subspace of it that contains all its binary vectors. Compute a basis of the lattice of integer vectors in the intersection from a Hermite normal form \citep{KB79}, reduce it by the algorithm of \citet{LLL82}, and retain the span of the basis vectors up to and including the last one whose Gram--Schmidt length is at most $\sqrt n$. Every binary vector is a lattice vector, and any lattice vector with a nonzero coefficient in the omitted tail has length greater than $\sqrt n$, by its last such coefficient, since all omitted Gram--Schmidt lengths exceed $\sqrt n$. The inequalities satisfied by reduced bases bound the length of every basis vector up to the last retained one by $2^{(n-1)/2}$ times the Gram--Schmidt length of the latter, and hence by $2^{2n}n$. The normal form computation and the basis reduction use only data of bit length polynomial in the dimensions. Free coordinate factors can be retained separately by applying this procedure to the other coordinates only. For a basis matrix $A_{\mathcal L}$ with these short columns,
\[
 \Pi_D=DA_{\mathcal L}(A_{\mathcal L}^\top DA_{\mathcal L})^{-1}A_{\mathcal L}^\top .
\]
This matrix has norm at most $\Lambda^{1/100}$, uniformly in $D$. Indeed, $\Pi_D^\top$ is the weighted least-squares fitted-value map. By Cramer's rule and the Cauchy--Binet formula, it is the convex combination of the maps $A_{\mathcal L}(A_{\mathcal L})_{\mathcal S}^{-1}$ applied to the sampled entries in $\mathcal S$, with weights proportional to $\det((A_{\mathcal L})_{\mathcal S})^2\prod_{i\in\mathcal S}d_i$, over the row sets $\mathcal S$ for which $(A_{\mathcal L})_{\mathcal S}$ is nonsingular; this is a weighted form of an identity for least-squares solutions, see \citet{BTT90}. This follows by expanding the numerator with one column of $A_{\mathcal L}$ replaced by the response. All inverse entries are bounded by the cofactor bound, and transposing costs at most a factor $n$.

\paragraph{Cutting the space.} If $\omega\in D\mathcal L$ is nonzero and $\mathbf1^\top\omega$ is zero or has magnitude at most $\Lambda^{-1}\size\omega$, one can find an integer vector $\zeta$ with $\zeta^\top\mathbf1=0$ and $\zeta\notin\mathcal L^\perp$ such that
\begin{equation}\label{eq:cut}
 \zeta^\top\chi\ne0\quad\Longrightarrow\quad |\omega^\top\chi|\ge\Lambda^{-1}\size\omega\qquad(\chi\in\{0,1\}^{N_0}).
\end{equation}
Approximate $\omega/\size\omega$ simultaneously by $\zeta/l$ with $\size{l\omega/\size\omega-\zeta}<2^{-20\hat n^3}$ and $1\le l\le2^{100\hat n^5}$: bisect to that precision divided by twice the denominator bound, and then apply \Cref{prop:dioph}. Then $\zeta^\top\mathbf1=0$ by integrality. If $\zeta\in\mathcal L^\perp$, applying $\Pi_D$ to the approximation contradicts $\size\omega>0$, since the cofactor bound above is at most $2^{8\hat n^2}$. This proves~\eqref{eq:cut}. All tests use polynomially many rational operations, even when $\omega$ has large input precision. In particular, if two weight vectors at the same demands have projected residuals within $\Lambda^{-3}\size\omega$ of $\omega$ and $-\omega$, then every $\chi\in\mathcal L$ excluded by the cut has margin at least $\size\omega/(2\Lambda)$ under one of them. Either side may also carry a larger positive factor. In using this observation we sometimes bound only the errors of the scalar products on binary vectors.

\paragraph{Storing certificates.} We never list coalitions. For each cut, we store the two weight vectors as lists of vertices of the original weight polytope whose convex hull contains them, padded with zeros on later voters; \Cref{lem:face} gives such lists with at most $n+1$ vertices. A vertex remains a vertex after padding, and at least one listed vertex works whenever a convex combination works. Between replacements of the state we keep the guarantee of a margin for a convex combination, which allows a bound on future losses using that combination. At a replacement we apply \Cref{lem:signs} with $K=n+1$, for each listed vertex $p$, to the vector $p\odot u-\beta$ with the safety deductions specified below. The resulting system contains the tested vector, and every vector in it has the same signs on integer forms of norm at most $n+1$. We close the strict inequalities to preserve weak nonnegativity (\Cref{sec:tools}), so substituting affine functions of the new variables retains all the required weak signs. Before substitution, the coefficients of these systems have bit length depending only on the dimensions. Auxiliary constants in a test such as $\chi^\top h\ge r$ are handled by using the vectors $(h,-r)$ and $(\chi,1)$. We invoke \Cref{lem:signs} only on explicitly known rational vectors with coefficient norm bound $n+1$; no comparison at the Nash utilities is used.

\subsection{The Correction and Its Estimates}\label{sec:correction}

Partition the current voters into a large block $\mathcal I$ and a recent block $\mathcal R$, with $\mathcal L=\mathcal L_{\mathcal I}\times\mathbb R^{\mathcal R}$. Use $D$, $d$, $e$ and $\Pi$ on $\mathcal I$ only. A set $\mathcal U$ of incoming voters is temporarily added. Take $a\in\mathbb R^{\mathcal I}$, put $z=(\Id-\Pi)a$, where $\Id$ is the identity, and impose $\size z\le R$. The new demands are
\[
 \hat u_{\mathcal I}=u_{\mathcal I}+a/w_{\mathcal I},\qquad \hat u_{\mathcal R\cup\mathcal U}\text{ free},\qquad
 \|a\|_{D^{-1}}^2=\sum_{i\in\mathcal I}a_i^2/d_i .
\]
For $k\in\{1,4\}$ and $c\in D\mathcal L_{\mathcal I}$, minimize
\begin{equation}\label{eq:qp}
 \cost(\hat u)-\mathbf1^\top a+\tfrac{k}{2}\|a+c\|_{D^{-1}}^2-\sum_{i\in\mathcal R\cup\mathcal U}\beta_i\log\hat u_i .
\end{equation}
The incoming coordinates have individual upper bounds specified later. Without logarithms, this is a convex quadratic program, using the covering linear program for $\cost$. Signed $\hat u_{\mathcal I}$ are allowed in the optimization; the estimates imply positivity wherever it is needed. During a trial, $u$ and $w$ are extended by zeros on $\mathcal U$. Empty blocks cause no difficulty.

Let $p$ be a supporting weight vector for $\cost(\hat u)$ given by the multipliers, and define
\[
 g=u_{\mathcal I}\odot(p_{\mathcal I}-w_{\mathcal I}),\qquad y=\Pi g=-k(\Pi a+c),\qquad
 g=-k(a+c)+D\xi .
\]
If $\nu$ is the outward normal of the box at $z$, stationarity gives
\begin{equation}\label{eq:box}
 \xi=-(\Id-\Pi)^\top\nu,\qquad
 \xi^\top a=-R\|\nu\|_1=-Z,\qquad
 \size\xi\le\Lambda^{1/50}Z/R,\qquad \Pi D\xi=0 .
\end{equation}
The last assertion uses $(\Id-\Pi)D\mathcal L_{\mathcal I}=0$. To verify the stationarity formula, note that the derivative of the supporting linear function in $a$ is $p_{\mathcal I}/w_{\mathcal I}$ and that of the linear payment term is $-\mathbf1$; adding the derivative of the penalty and the box normal gives zero. The identity $\Pi D\xi=0$ then removes the normal from the projected change in payments. On $\mathcal R$ we have $p_i\hat u_i=\beta_i$. On $\mathcal U$ we have $0\le p_i\hat u_i\le\beta_i$, with equality off the caps. We allow a multiplicative error of $\varphi$ in the right sides of these conditions, while the equations~\eqref{eq:box} remain exact. \Cref{sec:logs} justifies this implementation.

For weights $r$ and demands $l$ define
\[
 G_r(l)=\cost(l)-r^\top l+\sum_{i\in\mathcal R}\psi_i(r_il_i),
 \qquad \psi_i(t)=t-\beta_i-\beta_i\log(t/\beta_i).
\]
When evaluating on different voter sets, extend by zero on $\mathcal U$ as needed, using the sum only on $\mathcal R$. All terms are nonnegative. Cancellation of the logarithms gives the identity
\begin{equation}\label{eq:energy}
 G_w(\hat u)+G_p(u)+k(a+c)^\top D^{-1}a+Z=G_w(u)+G_p(\hat u)+p_{\mathcal U}^\top\hat u_{\mathcal U},
\end{equation}
where $G_p(\hat u)\le2\varphi^2\sum_{i\in\mathcal R}\beta_i$. To check the identity, subtract $G_w(u)+G_p(\hat u)$ from $G_w(\hat u)+G_p(u)$. The two cost values cancel. A coordinate of $\mathcal R$ contributes $-\beta_i\log(r_il_i/\beta_i)-\beta_i$ after cancellation against its linear payment; this term separates into a weight term and a demand term, so it cancels too. On $\mathcal U$ only $p_{\mathcal U}^\top\hat u_{\mathcal U}$ remains. On $\mathcal I$ the cross term is $g^\top D^{-1}a=-k(a+c)^\top D^{-1}a-Z$.

Write $\tau_l^r=\cost(l)-r^\top l$. We use two consequences of~\eqref{eq:energy}. When $\mathcal R=\mathcal U=\varnothing$,
\begin{align}
 \tau_{\hat u}^w+\tau_u^p+Z
 &\le \tau+kn\size{\Pi a+c}\size{c/d},\label{eq:fine}\\
 \tau_{\hat u}^w+\tau_u^p+Z+\tfrac{k}{2}\|a\|_{D^{-1}}^2
 &\le \tau+\tfrac{k}{2}\|c\|_{D^{-1}}^2 . \label{eq:rough}
\end{align}
For~\eqref{eq:fine}, write $a=(\Pi a+c)-c+z$ and use orthogonality in the $D^{-1}$ metric. Also $|\mathbf1^\top y|=|p^\top u-w^\top u|\le\tau+\tau_u^p$. For $\hat u_t=(1-t)u+t\hat u$ and $p_h=(1-h)w+hp$ with $0\le t,h\le1$, the projected residual on $\mathcal I$, computed with the old projection, is
\begin{equation}\label{eq:mix}
 \Pi(p_{h,\mathcal I}\odot\hat u_{t,\mathcal I}-\beta_{\mathcal I})
 =e+t\Pi a+hy+th\Pi\bigl(a\odot[-k(a+c)/d+\xi]\bigr).
\end{equation}
One bound for the norm of the last term is
\begin{equation}\label{eq:cross}
 \Lambda^{1/50}th\bigl(2k\|a\|_{D^{-1}}^2+k\|c\|_{D^{-1}}^2+\Lambda^{1/50}\size aZ/R\bigr).
\end{equation}
It is also bounded by $\Lambda^{1/50}th\size a\bigl(k\size{a+c}/d_{\min}+\size\xi\bigr)$. For mixtures, the cost gap is bounded by the convex combination of the four corner gaps with the product weights. For $G$ the same bound holds by convexity in each argument separately.

\subsection{Processing Comparable Budgets}\label{sec:buckets}

Consider a scale $s$ such that all voters with $\beta_i>s$ have been included. Introduce together the voters $\mathcal U$ with $s/H<\beta_i\le s$. Let $\mathcal I=\{i:\beta_i>Ms\}$, and let $\mathcal R$ consist of the other previously included voters. In this subsection, $j$ counts all reductions to date. Put
\[
 Y_j=\Lambda^{300\kappa_0-100j},\qquad R=Y_js.
\]
The large separation between $Y_j$ and $M$ permits us to ignore the entire recent block when making a cut. We maintain the following invariants.
\begin{enumerate}
\item At entrance, the projected residual on all included voters and the cost gap are at most $J^{-300}s$. The payments on $\mathcal R$ differ from $\beta_i$ by at most this amount, since their coordinates are free. Throughout, the payments on $\mathcal I$ stay between $\beta_i/2$ and $2\beta_i$; sharper slack for this assertion is checked below.
\item Each previous certificate has margin at least $\Lambda^{15}R$ even when the demands on $\mathcal I$ are decreased by $\Lambda^{15}R/w_i$ and the other demands are set to zero. Margins can be tested on the large part alone, charging the entire missing budget as an extra deduction. The subspace contains the free coordinates of $\mathcal R$. At the first scale these requirements are vacuous, and \Cref{sec:schedule} checks their propagation.
\item During retries, we allow $\size e\le Es$ and $G_w(u)\le Es$, where $E$ is initially $\Lambda$ and is multiplied by $\Lambda^{10}$ per reduction, per successful introduction, and on the first ordinary correction after a reduction. This gives at most $2n+2$ multiplications in a bucket, so $E\le\Lambda^{\kappa_0/10}$. The relaxation after an introduction is used only until the first correction without incoming voters.
\end{enumerate}

For each $i\in\mathcal U$, compute $t_i$ by maximizing the utility of voter $i$ subject to cost at most $\cost(u)+s$, the other incoming demands equal to zero, $\size a\le s$, $\size z\le R$, and old recent demands at least $u_{\mathcal R}/2$. Each such linear program has $0<t_i<\infty$, since adding $s$ to a best project of voter $i$ is feasible. Cap $\hat u_i$ at $Ht_i$, and use~\eqref{eq:qp} with $c=e$ and $k=1$. If $\mathcal U$ is empty, no caps are needed. From~\eqref{eq:energy} and $2|e^\top D^{-1}a|\le\|e\|_{D^{-1}}^2+\|a\|_{D^{-1}}^2$ we obtain
\begin{equation}\label{eq:coarse}
 G_w(\hat u)+G_p(u)+Z+\tfrac12\|a\|_{D^{-1}}^2
 \le G_w(u)+2ns\,\mathbf1_{\mathcal U\ne\varnothing}
       +2nM\varphi^2s+\tfrac12\|e\|_{D^{-1}}^2 \le \Lambda Es.
\end{equation}
In particular $\size{a/d}\le(4\Lambda E/M)^{1/2}$, and $\size{p_{\mathcal I}/w_{\mathcal I}-\mathbf1}\le\Lambda^{-10}$ by~\eqref{eq:box}. Below we use that $\psi_i(t)\le l$ implies $t\le4(\beta_i+l)$, which follows by considering $t/\beta_i\ge4$. Thus $w_{\mathcal R}^\top\hat u_{\mathcal R}$, $p_{\mathcal R}^\top u_{\mathcal R}$, $w_{\mathcal R}^\top u_{\mathcal R}$ and $p_{\mathcal R}^\top\hat u_{\mathcal R}$ are each at most $\Lambda Ms$.

\paragraph{An oversized correction.} If $\size a>\Lambda^3R$, take $t=R/\size a$ and keep only the old voters. Use $\hat u_t$ as demands and $p_t$ as weights, both restricted to those voters; dropping new demands can only decrease the cost. The weight vectors $w$ and $p_{2t}$ at these demands have opposite projected residuals on $\mathcal I$, up to an error of at most $\Lambda^5Es$. Indeed, in~\eqref{eq:mix} the main terms are $t\Pi a$ and $-t\Pi a$, and~\eqref{eq:cross} has the claimed bound since $t\size a=R$. The norm of $t\Pi a$ is between $R/2$ and $2R$. The sum of its entries has magnitude at most $\Lambda^3Ms$, since $y=-\Pi a-e$ and the payment difference on $\mathcal I$ at $u$ is bounded by $G_p(u)+G_w(u)$ plus the two recent payments. Apply~\eqref{eq:cut} on $\mathcal I$ to $t\Pi a$, and extend the cut by zeros. For each excluded coalition, one of the two weight vectors, restricted to $\mathcal I$, gives margin at least $R/(4\Lambda)$ even after deducting the total recent and incoming budgets. Zero weights outside $\mathcal I$ are harmless because the margin is strict. On $\mathcal I$ the witness weights differ from $p_t$ by a relative factor at most two. This gives the required safety for the next value of $j$.

At the retained center, the projected residual on $\mathcal I$ is at most $\Lambda^6Es$, by~\eqref{eq:mix} with $h=t$ and a change of projection. The gap measure is at most $\Lambda^3Es$, by separate convexity at the four corners of~\eqref{eq:energy}. To see the effect of dropping $\mathcal U$, first restrict $\hat u$ and $p$ at each corner and then mix. At the corner $(\hat u,p)$, restriction can increase the gap by at most $p_{\mathcal U}^\top\hat u_{\mathcal U}\le2ns$. At $(\hat u,w)$ the weight of every dropped coordinate is zero, and at the other two corners the demands of those coordinates are zero. Retry with the same $\mathcal U$ and the smaller subspace. Each old recent payment is at least $(1-t)^2$ times its old value; this bound is useful for numerical scales even when an individual payment is very small.

\paragraph{An ordinary correction.} If $\size a\le\Lambda^3R$, all caps are slack. Indeed, $\cost(\hat u)-\cost(u)\le\Lambda^5R$ by~\eqref{eq:coarse}, comparing to $w$ and bounding the old recent payments. Mixing $\hat u$ with $u$, with coefficient $s/(\Lambda^6R)$ on $\hat u$, satisfies the test linear program of each incoming voter separately. Hence $\hat u_i\le\Lambda^6Y_jt_i<Ht_i$. Accept $(\hat u,p)$, including the incoming voters. All recent payments now match to relative error $\varphi$, the support is exact, and on $\mathcal I$ the residual is at most $\Lambda^7Es$ by~\eqref{eq:mix} and~\eqref{eq:cross}. Continue without incoming voters, with the newly added voters in $\mathcal R$.

\paragraph{Refining the residual.} For subsequent ordinary corrections with $\mathcal U$ empty, if $\size e\le ls$ and $G_w(u)\le J^{-10000}s$, the same calculation gives
\begin{equation}\label{eq:improve}
 \size{e_{\rm new}}/s\le\Lambda^{12}(J^{-10000}+l^2/M).
\end{equation}
Indeed, the first three terms in~\eqref{eq:mix} cancel at $t=h=1$, and we use the first inequality of~\eqref{eq:coarse}, with $\|e\|_{D^{-1}}^2\le2nl^2s/M$, in~\eqref{eq:cross}. One ordinary correction after a retry restores the small gap. Allowing for the rounding of \Cref{sec:bits}, the right side of~\eqref{eq:improve}, with an extra factor $\Lambda^2$ for projection and rounding, is at most $\Lambda^{14}(J^{-10000}+l^2/M)$. For $J^{-5000}\le l\le\Lambda^{\kappa_0/10}$ this is at most $\Lambda^{14}(J^{-5000}+\Lambda^{\kappa_0/10}/M)\,l<2^{-60}l$, and for $l\le J^{-5000}$ it is at most $J^{-5000}$. Run $100\log_2J$ ordinary corrections after the last retry, restarting the count after any reduction. The first of them restores the small gap, and the others reduce the bound from $\Lambda^{\kappa_0/10}<J$ to $J^{-5000}$, since $2^{-60(100\log_2J-1)}J<J^{-5000}$. This gives error at most $J^{-4900}s$ on all current voters. The recent coordinates are free, and their payments match the budgets to within $\varphi Ms+3\eta$. Any reduction during refinement uses the rule for oversized corrections with $\mathcal U$ empty. Hence the bucket terminates after polynomially many steps. All relative changes on $\mathcal I$ per step are at most $\Lambda^{-10}$ for both utilities and weights, and each step changes $u_i$ by at most $\Lambda^3R/w_i$ there, before the smaller rounding errors.

\subsection{Implementing the Logarithmic Step}\label{sec:logs}

This subsection justifies the multiplier accuracy promised in \Cref{sec:correction}. The bounds also keep the bit complexity of the search independent of previous calls to \Cref{prop:lp}.

First consider the exact minimizer of~\eqref{eq:qp} with logarithms. It exists by coercivity of the quadratic in $a$, the bound $\cost(\hat u)\ge\max_i\hat u_i$, and the logarithmic divergence at zero. The Karush--Kuhn--Tucker conditions hold, for example by using the covering linear program and the polyhedral normal cone, and the argument giving~\eqref{eq:coarse} applies without multiplier error. If $\mathcal R\cup\mathcal U$ is empty, solve the quadratic program directly. Otherwise, scale the old recent coordinates by $u_i$ and the new ones by $t_i$. Their optimal ratios lie in $[J^{-10},J^{10}]$, as follows. For $i\in\mathcal R$, both $p_iu_i$ and $w_i\hat u_i$ are at most $\Lambda Ms$. Also $p_i\hat u_i=\beta_i$, and $w_iu_i\ge\beta_i/2^{3n+5}$, because retries lose at most a factor four apiece, ordinary corrections restore the payment, and the rounding errors below are smaller than $\beta_i/2^{4n+10}$. This gives both bounds. For $i\in\mathcal U$, the cap gives the upper bound. At the demands from the linear program defining $t_i$, feasibility of $p$ implies
\[
 p_it_i\le\cost(u)+s-p_{\mathcal I}^\top u_{\mathcal I}+2ns
 \le G_p(u)+p_{\mathcal R}^\top u_{\mathcal R}+(2n+1)s\le\Lambda^3Ms .
\]
If the cap is slack, use $p_i\hat u_i=\beta_i$ and $\beta_i>s/H$. These estimates require no prior bound on the ratios of the input budgets.

For fixed scaled coordinates, let $f$ be the minimum of the first three terms of~\eqref{eq:qp}, plus the negative logarithmic terms, with the constant logarithms of the units omitted. A quadratic program supplies a subgradient of the first part through the weights, multiplied by the coordinate units; add the rational derivatives of the logarithms. Divide the objective by $s$. On the box $[J^{-12},J^{12}]$ intersected with the caps, it is strongly convex with modulus at least $J^{-26}$, because each $\beta_i/s\ge1/H$. Its first part is coordinatewise nondecreasing. The implementation is as follows.
\begin{enumerate}
\item Find a point within $J^{-100000}$ of the minimizer in each scaled coordinate. Use central cuts at queried points by the subgradient, together with box cuts. Keep the best queried feasible point, evaluating logarithms to absolute objective error $J^{-300000}$. If no queried point is within $J^{-250000}$ of the minimum in objective value, all cuts retain the sublevel set within $J^{-260000}$ of the minimum. This set contains a cube of side $J^{-270000}$ immediately below the minimizer, since the first part can only decrease and the derivatives of the logarithms along that cube are bounded by $nMJ^{12}$. The volume decrease of the rational ellipsoid method gives a polynomial iteration bound, and strong convexity gives the stated accuracy.
\item Normalize every nonzero cut to maximum norm one, and round its coefficients by bisection to a dyadic grid of mesh at most $J^{-400000}/n$. Use the rational central-cut ellipsoid update of \citet{GLS88} on the rounded normal, tracking a concentric cube of half the side inside the retained cube. For queries inside the box, the normalized exact cut has a margin at its center against this smaller cube of at least a quarter of the original side, by containment of the larger cube. Rounding changes its value there by at most $2J^{12-400000}$, so the smaller cube is retained under the same contradiction hypothesis. Box cuts are exact. In dimension one use bisection. A zero subgradient is optimal. Logarithms on the box are evaluated by reducing to $[1,2]$ with powers of two and using the series for $-\log(1-z)$ with $0\le z\le1/2$. Only differences matter, and the quadratic part is compared exactly.
\item At the approximation $\tilde u$ in original units, replace each negative logarithmic term by its second-order Taylor polynomial at $\tilde u$, dropping the constant, and solve this quadratic program exactly. After division by $s$, the scaled gradients of the replacements at the true minimizer differ from the true gradients by at most $J^{-190000}$ per coordinate, by Taylor's formula. The replacements have strong convexity modulus at least $J^{-26}$ in the scaled coordinates. Adding the two variational inequalities, one at each minimizer, bounds the distance between the minimizers in these coordinates by $\sqrt nJ^{26-190000}$. One can omit the lower bounds on these variables in the quadratic program and keep the caps; the argument still applies by the first-order condition at the positive exact solution, and the solution of the quadratic program is positive. The multiplier target in coordinate $i$ is then
\[
 \beta_i\left(2\hat u_i/\tilde u_i-\hat u_i^2/\tilde u_i^2\right)
 =\beta_i\left(1-(\hat u_i/\tilde u_i-1)^2\right),
\]
as required. Multipliers on the caps give the inequality there, and stationarity in $a$ is unaffected.
\end{enumerate}

\subsection{Crossing an Empty Range of Budgets}\label{sec:empty}

Here all included voters are in $\mathcal I$, so there are no logarithms. Let $\beta_*=\min_{i\in N_0}\beta_i$. A scale $T\le J^{-100}\beta_*$ is available, with $\size e,\tau\le F^{-1}T$. All excluded coalitions have certificates with margin $T$ even at the reduced demands
\begin{equation}\label{eq:reserve}
 u_i(1-T/\beta_i).
\end{equation}
We call this property having \emph{reserve} $T$. Unless stated otherwise, a step may use $T/\Lambda^4$ of movement, measured in $\size{w\odot\Delta u}$, so that the previous reserve persists at least at $T/2$ by coordinatewise comparison. Changes in weights are kept small in relative terms. The next scale of incoming budgets is $s'$, or zero if there are no further voters. We arrange $s'\le T/J^{100}$ at entrance. To track the lower bound, set
\[
 \Theta_j=J^{10}F^{50(n-j)}s'.
\]
At each loop entrance $T\ge F^6\Theta_j$ when $s'>0$; in particular, we have room to lose a factor $F^{30}$ at a reduction. Throughout, movements and reserves compare utility coordinates in their own units, and no Euclidean conditioning of $V$ is assumed. The checks below use only~\eqref{eq:fine}--\eqref{eq:mix}. When the correction is much larger than the desired move, we shorten the move and the change in weights together.

\paragraph{A useful estimate.} Take $R>0$ and $\size c\le R$, and let $r=\size{\Pi a}$ and $l=\max(R,r)$. For $t\le1$ with $tl\le R$ and $h\le\min(2t,1)$,~\eqref{eq:fine} gives
\begin{align}
 t(\tau_{\hat u}^w+\tau_u^p+Z)&\le\tau+\Lambda R^2/\beta_*, \nonumber\\
 t\size{p/w-\mathbf1}&\le\Lambda^2(\tau/R+R/\beta_*), \label{eq:local}\\
 \size{\Pi(p_h\odot\hat u_t-\beta)-e-t\Pi a-hy}&\le\Lambda^3(\tau+R^2/\beta_*).\nonumber
\end{align}
Indeed, $\size a\le r+R$, $d_i\ge\beta_*/2$, and~\eqref{eq:box} bounds the normal. The gap of $(\hat u_t,p_h)$ is at most $5(\tau+\Lambda R^2/\beta_*)$ by the corner bound. Constant factors in $tl\le R$ only multiply the estimates by their squares. In the calls below the right side of the relative bound on the weights is tiny, so all retained weights are positive.

\paragraph{Projected penalty for the exact step.} For the exact correction below, use $k=4$, $c=e$ and $\tau=0$, and replace $\|a+c\|_{D^{-1}}^2$ by $\|\Pi a+c\|_{D^{-1}}^2$ in~\eqref{eq:qp}. This is a convex quadratic program, and its minimum is attained since $z$ is bounded. Now $g=y+D\xi$ and $y=-4(\Pi a+e)$, with the same equations~\eqref{eq:box}. The proof of~\eqref{eq:fine} is unchanged, with $\Pi a$ in place of $a$ in the penalty. Write $Y=\size y$. Thus $\tau_{\hat u}^w+\tau_u^p+Z\le nY\size{e/d}$ and $\size{p/w-\mathbf1}\le\Lambda^2Y/\beta_*$. For $0\le h\le t\le1$ with $tY\le R$, one has $\size{ta}\le3R$. Consequently, both the gap at $(\hat u_t,p_h)$ and the error in $\Pi(p_h\odot\hat u_t-\beta)=e+t\Pi a+hy+\text{error}$ are at most
\begin{equation}\label{eq:tiny}
 \Lambda^4tYR/\beta_* .
\end{equation}
This follows by the corner bound and by expanding the product. The projection inside the penalty is essential: it removes the term $-4z/d$ from the relative change in weights, so this estimate remains proportional to $Y$ even for arbitrarily small $Y$.

\paragraph{Obtaining exact support.} At a loop entrance, run~\eqref{eq:qp} with $k=1$, $c=e$, $R=T/\Lambda^8$ and the ordinary penalty. If $r>\Lambda^3R$, set $t=R/r$. At $\hat u_t$ the two weight vectors $w$ and $p_{2t}$ have projected residuals within $\Lambda^{15}(\size e+\tau+T^2/\beta_*)$ of $\pm t\Pi a$, and the sum of the entries of $t\Pi a$ is within the same bound of zero by~\eqref{eq:fine}. Cut as in~\eqref{eq:cut}, keep $(\hat u_t,p_t)$, and replace $T$ by $R/\Lambda^{10}$. The new projected error and gap are bounded by $\Lambda^{16}(\size e+\tau+T^2/\beta_*)$ in old units, by~\eqref{eq:local} and a change of projection. The reserve follows since the witness weights differ by at most a factor two from the retained weights and $d_i\le2\beta_i$. Restart the loop.

If $r\le\Lambda^3R$, the same proof of~\eqref{eq:local} with $t=1$ and $l\le\Lambda^3R$ incurs at most another factor $\Lambda^7$. Accept $(\hat u,p)$, which has exact support. Its error is at most $\Lambda^{15}(\tau+T^2/\beta_*)$ by cancellation in~\eqref{eq:mix}. Repeat this unscaled correction once with a fresh projection; if it is oversized, use the same cut. Otherwise, the resulting error is at most $\Lambda^{-5}T^2/\beta_*$ with exact support: the first move gives exact support, so $\tau=0$ in the second, the linear terms of~\eqref{eq:mix} cancel at $t=h=1$, the remaining term is at most $\Lambda^7\cdot\Lambda^3R^2/\beta_*=\Lambda^{-6}T^2/\beta_*$ by the proof of~\eqref{eq:local}, and the new projection costs at most a factor $\Lambda^{1/100}$. The two unscaled moves together use less than $T/\Lambda^4$, since each has $\size a\le(\Lambda^3+1)R$ and the relative change in weights is less than $\Lambda^{-10}$. We use the reduced reserve $T/2$ after these moves.

The loop tolerates a run of consecutive oversized cuts. If the entrance error divided by $T$ starts below $F^{-1}$, it may grow by a factor $\Lambda^{50}$ per such cut plus $\Lambda^{50}T/\beta_*$, and it stays below $F^{-1/2}$ for at most $n$ cuts. In the above test of the second correction, the first correction adds at most another factor $\Lambda^{16}$, which is covered by using $\Lambda^{80}$ per cut. The other types of restart below restore a ratio below $F^{-1}$. This convention also covers the rounding of \Cref{sec:bits}.

\paragraph{Testing the spread of supporting weights.} Decompose the exactly supporting $w$ as $\sum_a\alpha_aw^a$ with at most $n+1$ positive coefficients and vertices $w^a$ of $\mathcal W$, by \Cref{lem:face}. Every vertex in this list supports $u$. Test whether, for some $a$,
\begin{equation}\label{eq:seedtest}
 \size{\Pi(\alpha_a(w^a-w)\odot u)}>T/F^{10}.
\end{equation}
If so, write $f=\alpha_a(w^a-w)$ and $T_1=T/F^{20}$, and choose $\lambda>0$ so that $c=\Pi(\lambda f\odot u)$ has norm $T_1$. Then $\lambda\le F^{-10}$, $\size{f/w}\le1$ and $\mathbf1^\top c=0$. Run~\eqref{eq:qp} with $k=4$, $R=T_1$ and this $c$. This is the extra reduction needed to bound bit lengths.

If $r<T_1/\Lambda^5$, then at the original $u$ the weight vectors $w+\lambda f$ and $p$ have projected residuals within $T_1/\Lambda^4$ of $c$ and $-4c$, respectively, since $y=-4(\Pi a+c)$ and $\size e\le\Lambda^{-5}T^2/\beta_*$. Cut using $c$, retaining the original pair. If $r\ge T_1/\Lambda^5$, put $t=T_1/\max(T_1,r)$, and at $\hat u_t$ use the weight vectors
\[
 w,\qquad \tilde w=w+2t\lambda f+\tfrac t2(p-w).
\]
The second is a convex combination of $w$, $w^a$ and $p$. The two residuals are within $\Lambda^6(T^2/\beta_*+\lambda T_1)$ of $t\Pi a$ and $-t\Pi a$. Indeed, $2tc+(t/2)y=-2t\Pi a$, and the extra product error is bounded by $2t^2\lambda\size\Pi\size a$. The sum of the entries of $t\Pi a$ has magnitude at most $\Lambda^2T_1^2/\beta_*$ by~\eqref{eq:fine} and $\mathbf1^\top c=0$. Cut using $t\Pi a$, and retain the midpoint of the two weight vectors at $\hat u_t$. Its gap is at most $\Lambda^6(T^2/\beta_*+\lambda T_1)$, since $w+\lambda f$ supports the old demands and its relative change in weights is at most $\lambda$. The new projected error has the same bound with $\Lambda^7$ in place of $\Lambda^6$. In either case set $T'=T_1/\Lambda^{16}$ and restart. This leaves error and gap below $F^{-2}T'$ and provides reserve $T'$.

\paragraph{Replacement and exact correction.} When~\eqref{eq:seedtest} fails for every vertex, apply the replacement of \Cref{sec:replace}. It returns an exactly supporting pair with error at most $T/F^5$ and reserve $T$, where $T$ now denotes the new scale; this scale satisfies $T\le J^{-100}\beta_*$ and is at least $1/\Lambda^5$ times its old value. The lower bound on $T$ at loop entrance can lose this factor here. Run the projected penalty with $R=T/\Lambda^8$, $k=4$ and $c=e$, and let $Y=\size y$.

If $Y=0$, then $p=w$ by the projected stationarity and~\eqref{eq:fine}, $\Pi a=-e$, and $(\hat u,w)$ satisfies~\eqref{eq:goal}. On the final prefix, return the allocation. If another prefix remains, hand off this pair with half the current reserve.

If $Y>\Theta_j$, use $t=\min(1,R/Y)$. For $t=1$, use $w$ and $p_{1/2}$ at $\hat u$; the projected residuals are $\mp y/4$ up to~\eqref{eq:tiny}. For $t<1$, use $w$ and $p_{t/2}$ at $\hat u_t$; the residuals are $\mp ty/4+(1-t)e$ up to~\eqref{eq:tiny}. The extra error is at most $R\Lambda^8/F^5$, since here $tY=R$. The sum of the entries of $ty$ has magnitude at most $ntY\size{e/d}\le\Lambda^{-5}tY$ by~\eqref{eq:fine}. Cut using $\omega=ty/4$; the relative bound on the sum of entries is unchanged by this scaling, and the errors are below $\Lambda^{-3}\size\omega$. Keep the midpoint weights. The new reserve is $tY/\Lambda^{12}$, and the new residual and gap divided by this reserve are below $F^{-2}$. This scale can be arbitrarily small on the last prefix; on a nonfinal prefix it is above $F^6\Theta_{j+1}$. Restart.

Finally, suppose that $0<Y\le\Theta_j$ and $s'>0$. Accept $(\hat u,p)$, which has exact support and residual at most $\Lambda^3\Theta_j$. Run an ordinary correction with $k=1$, $c=e$ and $R_1=F^4\Theta_j$. If $\size{\Pi a}\le\Lambda^3R_1$, the residual after accepting support is at most $\Lambda^{15}R_1^2/\beta_*$ by~\eqref{eq:local}. We arrange $s'/\beta_*\le J^{-900}$, so this is below $J^{-600}s'$. If the correction is oversized, scale to $t=R_1/\size{\Pi a}$ as before. Then the two residuals at $\hat u_t$ for $w$ and $p_{2t}$ are within $\Lambda^{10}(\Theta_j+R_1^2/\beta_*)$ of $\pm t\Pi a$. Cut using $t\Pi a$ and retain $(\hat u_t,p_t)$; this gives a reduction with reserve $R_1/\Lambda^{10}$ and ratio below $F^{-2}$. Thus a nonfinal prefix ends with exact support, residual at most $J^{-600}s'$ and reserve at least $J^9s'$, or performs another reduction. The entrance and induction bounds on scales follow by multiplying the displayed losses, including the loss at replacement. In the case without a reduction, the unused part of the reserve suffices.

\subsection{Replacing a State Without Long Coefficients}\label{sec:replace}

This subsection describes the replacement used when~\eqref{eq:seedtest} fails. All data of the new linear program, except for a single fixed reference in the second version, have bit length polynomial in the original input length, independently of the previous computations. This property is stronger than polynomial overhead relative to the preceding state.

Write $O_{\mathcal L}$ for the orthogonal projection onto $\mathcal L$, and put $h^a=w^a\odot u-\beta$. At the exact state before replacement,
\[
 \size{\alpha_aO_{\mathcal L}h^a}\le2\Lambda T/F^{10}
\]
by the failed tests and the tiny residual after obtaining support. Keep as variables utility demands $l$ on the same face, imposing
\[
 \cost(l)\le(w^0)^\top l,\qquad (w^a)^\top l=(w^0)^\top l
\]
for all listed vertices, where index zero has a largest coefficient. The first constraint uses an explicit covering allocation. Hence every mixture of the listed vertices supports $l$. Below, rounding a bounded number to a specified additive mesh means bisection using comparisons. Choose the mesh $\delta=\Lambda^{-100}$; stated constant multiples of this precision are achievable by extra bisections.

\paragraph{First replacement of a range.} At this replacement $T$ is an explicit multiple of an input budget share by a number whose bit length depends only on the dimensions, as verified below. We cannot assume any short estimate of the utility units. For each vertex form the entries
\[
 r_i^a=\alpha_aw_i^au_i/\beta_i\in[0,2].
\]
Drop from the mixture the indices other than zero all of whose entries are at most $\delta$. Since $(w^a)^\top u=w^\top u$ lies between $\beta(N_0)/2$ and $2\beta(N_0)$, each dropped coefficient is at most $2\delta$. For index zero, impose by short linear bounds that $\alpha_0^{\rm rd}w_i^0l_i/\beta_i$ is within $10\delta$ of the rounded $r_i^0$, where $\alpha_0^{\rm rd}$ is $\alpha_0$ rounded to mesh $\delta^2/2$. The old point satisfies these bounds, since $w_i^0u_i/\beta_i=r_i^0/\alpha_0\le2(n+1)$ and hence $|\alpha_0^{\rm rd}-\alpha_0|\,w_i^0u_i/\beta_i\le(n+1)\delta^2\le\delta$, while rounding $r_i^0$ costs at most another $\delta$. Also impose
\[
 \size{O_{\mathcal L}(w^0\odot l-\beta)}\le\Lambda^3T/F^{10}.
\]
For each other retained index, choose a pivot $i(a)$ maximizing $r_i^a$, and choose a positive short rational $q_a$ within relative error $\delta$ of $r_{i(a)}^a$; mesh $\delta^2/2$ suffices. Define, symbolically,
\[
 \gamma_a(l)=q_a\beta_{i(a)}/(w_{i(a)}^al_{i(a)}).
\]
Impose the following linear constraints by multiplying through by the positive denominator:
\begin{align*}
 \bigl|\gamma_a(l)w_i^al_i/\beta_i-(r_i^a)^{\rm rd}\bigr|&\le10\delta,\\
 \bigl|\gamma_a(l)-\alpha_a^{\rm rd}\bigr|&\le10\delta,\\
 \gamma_a(l)\size{O_{\mathcal L}(w^a\odot l-\beta)}&\le\Lambda^3T/F^{10}.
\end{align*}
The upper bound on $\gamma_a$ forces positivity of the denominator, and the old point is feasible. Impose the certificate constraints from the stored vertices, using \Cref{lem:signs} at the old $u$ with the affine tests
\[
 \chi^\top\bigl[p\odot((\mathbf1-T/(4\beta))\odot l)-\beta\bigr]-T/4,
\]
where $T/(4\beta)$ is taken componentwise. Each previously excluded coalition has a nonnegative test at some vertex, by the old reserve, including the small movements before replacement. Closing the sign-preserving regions ensures the same weak inequality at the new point. We may impose $0\le l_i\le4$, since the old point has $\cost(u)\le2$ by the bounds on payments and exact support. Take a vertex of this linear program. Use the coefficients $\gamma_a(l)$, and give the remainder to vertex zero. The latter coefficient differs from $\alpha_0$ by at most $20(n+1)\delta$ and is positive. Its component contributions change by at most $\Lambda\delta$ in units of $\beta_i$, since $\alpha_0\ge1/(n+1)$. Thus all payments change by at most $\Lambda^2\delta\beta_i$. The new projected error is at most $\Lambda^6T/F^{10}$, by summing the bounds and applying the new projection. This proves the claims with new reserve $T/4$. Retain the returned utility units $\bar u$ as the fixed reference for this empty range.

\paragraph{Later replacements of the same range.} Maintain $u_i/\bar u_i$ between $2^{-3n-3}$ and $2^{3n+3}$. To do this, impose on $l_i$ an interval that contains $u_i$, lies between $u_i/2$ and $2u_i$, and has endpoints that are dyadic multiples of $\bar u_i$ obtained by bisection. There are at most $n+1$ replacements, and the total relative drift between them is less than $1/10$. Drop indices as before. For each retained coefficient, obtain a fixed rational $\widehat\alpha_a$ within relative error $\Lambda^{-150}$ of $\alpha_a$. For a pivot with $r_i^a\ge\delta$, use $\beta_i/(w_i^a\bar u_i)$ as the unit; the ratio lies between $\delta2^{-3n-3}$ and $2^{3n+4}$, so bisection suffices. Index zero can also be estimated directly. Assign the remainder to index zero. This gives short coefficients relative to the fixed reference, with the same small additive change for index zero.

Let $t$ be a variable with $0\le t\le J^{-100}\beta_*$. Impose the face constraints, the intervals just described, and, for each retained $a$, the linear bounds on contributions, within $\Lambda^{-90}$ of the rounded $r_i^a$, using the fixed coefficients, as well as
\[
 \widehat\alpha_a\size{O_{\mathcal L}(w^a\odot l-\beta)}\le\Lambda^4t/F^{10}.
\]
Use the remainder coefficient for index zero. To handle the reserve without multiplying $t$ by a variable, take fixed $U_i$ between $2u_i$ and $4u_i$, using the same reference. Apply \Cref{lem:signs} to the affine tests
\[
 \chi^\top\bigl[p\odot(l-tU/\beta)-\beta\bigr]-t
\]
at $(u,T/8)$, including the last scalar as a coordinate. The old point satisfies the required bounds at $T/8$, and every excluded coalition still has a vertex with nonnegative test. Maximize $t$ and take an optimal vertex. Since $l_i\le U_i$, this supplies reserve $t\ge T/8$, and the bound on the projected error follows as before. Neither the old scale nor the old utilities occur as coefficients of the linear program; apart from the original input and short discrete choices, the only carried numerical data are the single fixed reference. This proves the claims about replacement.

\subsection{Schedule, Reserves and Numerical Accuracy}\label{sec:schedule}

Sort the voters by nonincreasing share. Begin with the empty prefix, $s=\max_i\beta_i$, the full subspace and no certificates. When $\mathcal I$ is empty, its norms and penalty terms are zero, there is no oversized correction, and all statements involving its smallest diagonal entry are unnecessary.

A run of budget scales begins at the largest share not yet processed. Process the bucket $(s/H,s]$ by \Cref{sec:buckets}. Let $s'$ be the largest remaining share, or zero. If $s'>J^{-1000}s$, move down by powers of $H$ to the next occupied bucket, skipping empty buckets. Otherwise, end the run and use \Cref{sec:empty} with initial $T=J^{-200}s$ and next share $s'$. If that procedure hands off to another run, start it at $s'$. The total number of occupied buckets is at most $n$, and the number of powers of $H$ tested between adjacent occupied buckets of a run is at most $1+1000\log_HJ$. There is no search through an unbounded ratio. At a handoff, extend $\mathcal L$ by the new free coordinates as voters are added.

We check the quantitative invariants.
\begin{itemize}
\item At the end of a bucket, the active residual and gap are at most $J^{-4900}s$. If the next bucket in this run uses scale $\tilde s$, then $\tilde s>J^{-1000}s$, so the entrance bound holds even after changing the projection to the new large block. At the end of a run, $\beta_*>s/H$, and the initial $T$ satisfies all the upper and lower bounds for crossing an empty range. At a handoff, the residual is small enough by the estimate $J^{-600}s'$.
\item A previous bucket had every voter that was then recent free. A reduction involves only voters that are then larger than $Ms$, so all later recent coordinates are free. The procedure for short subspaces preserves the relevant free coordinate factors, since it may be applied to the large part alone. In the procedure for an empty range, all included voters are large for the next run.
\item At a reduction in a bucket, the new margin on the large voters alone is at least $R/(4\Lambda)$, even after charging the budgets of the omitted voters. The subsequent $R$ is at most $R/\Lambda^{100}$, and the $R$ of the next bucket is smaller by at least a factor $H$. A witness has each weight on its support at most twice the retained weight at creation. All subsequent changes on these coordinates until the next replacement have total relative size less than $1/10$, since there are fewer than $\Lambda$ moves with relative change at most $\Lambda^{-10}$ per move, apart from the smaller rounding errors. Thus the total possible loss on its support is at most $4n$ times the sum of the bounds on $\size{w\odot\Delta u}$, which is at most $4n\Lambda\cdot\Lambda^3R/\Lambda^{100}$ after this cut. This also permits the stated reserve $\Lambda^{15}R_{\rm next}$. Incoming budgets after a bucket sum to at most $ns/H$, and those during a retry to at most $ns$; these fit the unused part of the margin. A certificate already present at entrance survives the moves by the same estimate, using its deductions at entrance. More formally, when a guarantee at entrance is given at reduced demands, compare future reduced demands coordinatewise to those demands, and charge additional budgets against its scalar margin. This avoids assuming a bound on a vertex weight relative to $w$ after a replacement.
\item On entering an empty range, every certificate therefore has reserve~\eqref{eq:reserve} with $T=J^{-200}s$. During such a range, the local checks of reserves use $u_i/\beta_i\le2/w_i$ and $u_i/\beta_i\ge1/(2w_i)$. For a new certificate, the loss in~\eqref{eq:reserve} is at most $4nT_{\rm new}$ by relative closeness of the witness. For an old one, after an unscaled correction or a cut, the reduced demands dominate the former reduced demands if the new reserve is at most half the former one and movement is at most $T/10$ in the indicated units. The linear program for replacement directly imposes the new reserve, even if it increases. At a handoff, $J^9s'$ exceeds $10\Lambda^{15}Y_0s'+10ns'$. This implies the guarantee at entrance to the next bucket, since no previously included voter is recent there.
\item At ordinary acceptance, all recent payments are within relative error $\varphi$ of their targets; when a recent voter becomes large, this has already occurred. Relative movements of large payments away from their current levels are less than $\Lambda^{-10}$ per optimization step, up to harmless constant factors, by~\eqref{eq:coarse},~\eqref{eq:local} and the scaled formulas for the weights. At replacement, the additional changes are below $\Lambda^{-80}$ in units of $\beta_i$. The total number of moves is less than $\Lambda$, since all loop counts above are polynomials in $\hat n$ and $\log\Lambda$. Including the rounding below, this establishes the factors $1/2$ and $2$ inductively. In particular, all accepted demands and weights are positive.
\end{itemize}

\subsection{Bit Lengths Between Replacements}\label{sec:bits}

A bound on the number of calls to \Cref{prop:lp} alone does not control repeated growth of the bit lengths of rationals, so we describe the implementation. A \emph{fresh} state is one obtained by a bounded number of operations of polynomial bit length on the original data, with a bit bound independent of the number of past reductions. Throughout this subsection, a bounded number of layers of linear or quadratic programs means an absolute constant number of them, together with basic rational linear algebra and computations of bit length polynomial in the dimensions. For vertices of linear programs we use lexicographic optimization, representing earlier coordinate optima by basis determinants of the same original polyhedron; equivalently, we fix an optimal face by its dual tight rows and walk to a vertex using the original rows. Such operations have ordinary polynomial bit bounds.

\paragraph{A rounding operation.} Suppose that we can round $u$ downward to a vector $l$ of controlled bit length such that $0\le w_i(u_i-l_i)\le\eta$ and $l_i/u_i\ge1-\Lambda^{-100}$, where $\eta$ is much smaller than the current error tolerances. Suppose also that the current target residual, projected on $\mathcal L$ by $O_{\mathcal L}$, is at most $\mu\eta$ for some $\mu$ of bit length depending only on the dimensions. Keep $l$, and solve a linear program in the weights with the following constraints, taking a vertex.
\begin{enumerate}
\item Impose $p\in\mathcal W$, and preserve $O_{\mathcal L}(p\odot l-\beta)$ to additive accuracy $\eta$ per coordinate by bounding it between grid endpoints determined by the old $w$. Include all free coordinates.
\item For each coordinate, keep $p_il_i/\beta_i$ within relative error $\Lambda^{-80}$ of $w_il_i/\beta_i$, by an interval containing it. Relative bisection here uses only numbers between $2^{-4n-10}$ and $10\Lambda MHE$, by the bounds on old recent payments and the estimates for large payments.
\end{enumerate}
The old weight vector is feasible. Since $\mathbf1\in\mathcal L$, the total payment changes by at most $2n\eta$ in addition to the rounding of utilities. Monotonicity of $\cost$ bounds the new gap by the old gap plus $4n\eta$. The new projected residual is bounded by $\Lambda$ times the old residual plus $\Lambda\eta$, using $\Pi_{\rm new}\Pi_{\rm old}=\Pi_{\rm new}$. On free coordinates the absolute error is at most $3\eta$. On the recent block, the derivative of $\psi_i$ at intermediate payments is bounded by $2^{4n+12}$, so the gap measure increases by at most $\Lambda\eta$. The relative changes in individual weights are below $\Lambda^{-70}$. For the relative intervals, use a mesh $\Lambda^{-100}2^{-4n-20}$ on the indicated range; all endpoints scaled by budgets then have the required short descriptions. This linear program uses the rounded utilities and short grid indices, never the old weights as coefficients. In the procedure for buckets, one can use $O_{\mathcal L_{\mathcal I}}$ and the free coordinates separately. No linear program is needed to round a point at which exact support is about to be used, and a final output is never rounded.

\paragraph{Within a run of buckets.} At the start of a run, keep the demands $u^0$ and weights $w^0$ of the voters already present, the reference voters $N^0$, as a fixed reference. They have a fresh bound by the argument below. Let $s_0$ be the first scale in the run; the run spans a factor at most $J^{1001(n+1)}$. Round after every accepted or shortened move, with $\eta=J^{-30000}s$. For reference voters,
\[
 \size{w^0\odot(u-u^0)}\le\Lambda^{10}Y_0s_0 ,
\]
by summing the bounds on movement, since all these voters are large. Round each displacement downward in units $\eta/(10w_i^0)$ by bisection. This uses only a polynomial number of comparisons, even when $s_0$ is extremely small relative to the old budgets.

For voters introduced within the run, the utility units need not be known. Compute the maximum $U_i$ of the utility of voter $i$ subject to the reference voters being at their rounded lower bounds and to total cost at most
\[
 \beta(N^0)+\Lambda^{20}Y_0s_0 .
\]
These linear programs depend only on the fixed reference, the original data and short choices. We have $u_i\le U_i$. Indeed, $\cost(u)=\sum_id_i+\tau$ differs from the present total budget by at most $\Lambda^5Ms$ during retries, by the estimates of residuals and recent payments, and the total added budget is at most $ns_0$. Conversely, testing the optimum of the linear program with the current weights gives $w_iU_i\le2\Lambda^{20}Y_0s_0+\Lambda^6Ms_0$. To see this, subtract the payments of the rounded reference voters; their sum is at least $\beta(N^0)-\Lambda^6Ms_0-3ns_0-\Lambda\eta$, by the total residual and because payments of large voters outside the reference are at most twice their budgets. Since $w_iu_i\ge\beta_i/2^{4n+10}$, the ratio $U_i/u_i$ is at most a power of two whose exponent depends only on the dimensions. Round down in units $U_i/2^k$ with $k=10^6(n+1)\log_2J$, which ensures both conditions of the rounding operation. This argument includes the first run, which has no reference voters. The grid indices for the projected residual are short, since the residual is at most $\Lambda^5Ms$ on the full prefix. Rounding losses are covered by the slack in~\eqref{eq:improve} and in the bounds for retries. Thus each iteration starts from data with a bit bound polynomial in the fixed reference and the original input, without iterating the bound.

\paragraph{During a run of reductions in an empty range.} Start a new rounding reference at entrance into the range and immediately after each replacement followed by its exact correction and any resulting cut, keeping its $u^0$, $w^0$ and $T^0$. Until the next replacement, round after reductions with $\eta=J^{-20}T_{\rm new}$, never between the bounded number of tests for exact support. Round the utility displacements as above in units $\eta/(10w_i^0)$. The total displacement is at most $10T^0$ in these units of payment, and $T^0/T_{\rm new}$ is at most $(F^{25})^{n+1}$, because only the prescribed reductions from oversized corrections and supporting vertices intervene. The projected residual is bounded by the old scale times a factor depending only on the dimensions. Thus all indices are short, and the rounding operation preserves the stated error bounds with room to spare. To allow the tiny loss in a reserve at a cut, one may always use half the stated new reserve, including in the subsequent tests of scales; this changes the displayed ratios of scales by at most a factor two per cut. The exact step producing an arbitrarily small scale is taken only after a replacement, so its output forms a new reference directly, without rounding relative to the former scale.

\paragraph{Why the reference bounds do not compound.} The first replacement in each empty range uses a scale obtained by multiplying $J^{-200}s$ by at most $n$ fixed short factors, and its lists of supporting vertices involve only original vertices. Its linear program therefore gives a bound depending only on the input. Later replacements use only the fixed reference from that first linear program. A handoff happens only after a replacement and a constant number of further quadratic programs, so the reference for each new run of buckets has a fresh bound as well. Initial references for empty ranges are obtained from a single run with such a bound. The numbers $\mu$ in the rounding operation and the precisions of all bisections have polynomial bit descriptions in the dimensions alone. The estimates use no floor function and no extraction of bits of a long rational.

\begin{algorithm}[htbp]
\caption{A strongly polynomial algorithm for a rational core allocation}\label{alg:strong}
\begin{algorithmic}[1]
\Require budget shares $\beta$ and valuations $V$ with row maxima one
\Ensure a rational core allocation $x$ and the final state $(u,w)$
\Statex
\Statex \textbf{Stage 1: Initialize} (\Cref{sec:schedule})
\State Sort the voters by nonincreasing share; start with the empty prefix, $s=\max_i\beta_i$, the full subspace and no certificates.
\Statex
\Statex \textbf{Stage 2: Process the occupied buckets of a run} (\Cref{sec:buckets,sec:logs})
\State For each occupied bucket, repeat the trial with the incoming voters until it is ordinary; an oversized trial retains only the old prefix and reduces $\mathcal L$.
\State With the new prefix fixed, run ordinary corrections without incoming voters, restarting the count after each reduction, until $100\log_2J$ consecutive ordinary corrections have been made.
\State If the next share exceeds $J^{-1000}s$, process the next occupied bucket.
\Statex
\Statex \textbf{Stage 3: Cross an empty range} (\Cref{sec:empty,sec:replace})
\State Obtain exact support by two corrections; if either is oversized, reduce $\mathcal L$ and restart this stage.
\State Test the supporting vertices by~\eqref{eq:seedtest}; if the test succeeds, reduce $\mathcal L$ and restart this stage.
\State Replace the state by the linear program of \Cref{sec:replace}, and run the projected penalty.
\State A zero signal solves the prefix. A signal above $\Theta_j$ gives a reduction and restarts this stage. For an intermediate signal, run the last ordinary correction, which either reduces $\mathcal L$ and restarts this stage or finishes the prefix to the required accuracy.
\Statex
\Statex \textbf{Stage 4: Hand off or finish} (\Cref{sec:schedule})
\State If voters remain, begin a new run at the largest remaining share and return to Stage~2.
\State Otherwise $\Theta_j=0$, finishing requires a zero signal, and we return the state $(u,w)$ and an allocation $x$ attaining $\cost(u)$.
\end{algorithmic}
\end{algorithm}

\Cref{alg:strong} summarizes the control flow; every move in Stage~2 includes the rounding of \Cref{sec:bits}, and Stage~3 uses the rounding rule for empty ranges.

\paragraph{Operation count.} Each occupied bucket introduces at least one voter. If $k_0$ is the number of voters already included, then $k_0-\dim\mathcal L$ is unchanged by introductions and increases by at least one at every cut, and it never exceeds $n$. In the loop for an empty range, a replacement is followed by a reduction, a handoff or termination. The tests, the computations of short subspaces, the sign-preserving systems, the rational ellipsoid computations, and the dimensions of the linear and quadratic programs are all polynomial in $n$ and $m$. This gives the claimed bounds on the numbers of operations and bit lengths.

\paragraph{Input model.} The proof uses exact rational arithmetic and comparisons, including access to the explicitly given rational data. The only numerical approximations are bisections in specified units and the rational algorithms above. Even the very large scales are powers of two with polynomially many bits. The algorithm never compares quantities at the Nash utilities, so it need not distinguish a zero affine form at an irrational Nash optimum from an arbitrarily small nonzero value.

\paragraph{Correctness of \Cref{alg:strong}.} \Cref{alg:strong} terminates after polynomially many steps by the operation count, and all rationals it computes have polynomial bit length by \Cref{sec:bits}. At termination, the final covering linear program and the argument following~\eqref{eq:goal} show that the returned allocation is in the core. It is rational, since it is computed by \Cref{prop:lp}.

\subsection{Nearby Budget Shares and the PF Value}\label{sec:nearby}

We first bound the payments at termination. We then apply \Cref{alg:strong}, unchanged, to an instance with copies of a project. The copies raise the dimension, which pushes the payment error of \Cref{lem:drift} below $\varepsilon/2$.

\begin{lemma}\label{lem:drift}
When \Cref{alg:strong} terminates, its final state satisfies $|d_i/\beta_i-1|\le\Lambda^{-7}$ for every voter $i$.
\end{lemma}

\begin{proof}
Fix a voter $i$ and consider the last ordinary acceptance at which $i$ is incoming or recent. All caps are slack at an ordinary acceptance, so $|d_i/\beta_i-1|\le\varphi$ right after it (\Cref{sec:correction,sec:buckets}). Each bucket ends with $100\log_2J$ consecutive ordinary corrections, so no retry changes the coordinate of $i$ while it is still recent, and afterwards $i$ belongs to the large block, also while an empty range is crossed (\Cref{sec:schedule}). Each later optimization step changes $w_i$ and $u_i$ by relative amounts $O(\Lambda^{-10})$, and a shortened step scales both changes (\Cref{sec:buckets,sec:empty,sec:schedule}). A replacement changes $d_i$ by at most $\Lambda^{-80}\beta_i$ (\Cref{sec:replace}), and a rounding changes $w_i$ by a relative amount at most $\Lambda^{-70}$ and $u_i$ by a relative amount at most $\Lambda^{-100}$ (\Cref{sec:bits}). Since $d_i\le2\beta_i$, each move changes $d_i$ by at most $\Lambda^{-8}\beta_i$. All loop counts are polynomial in $\hat n$ and $\log\Lambda$, so there are fewer than $\Lambda/2$ moves, and $|d_i-\beta_i|\le\varphi\beta_i+\Lambda^{-7}\beta_i/2\le\Lambda^{-7}\beta_i$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:strong}]
Let $h=\lceil\log_2(2/\varepsilon)\rceil$, computed by repeated halving, and append $h$ copies of the first column of $V$. Run \Cref{alg:strong} on the resulting instance with $m+h$ projects, let $(u,w)$ be its final state and $d=w\odot u$, and let $x$ be the allocation obtained from the returned allocation by adding the spending on the copies to the first project. The two allocations give every voter the same utility, and a deviation in the original instance is a deviation in the padded instance that spends nothing on the copies. Hence $x$ is in the core of the original instance.

At termination,~\eqref{eq:goal} and $\mathbf1\in\mathcal L$ give $\sum_id_i=\sum_i\beta_i=1$, and the returned allocation spends $\cost(u)=w^\top u=1$. In the units of \Cref{sec:strategy}, its utilities dominate $u$ and equal those of $x$, so $1=w^\top u\le w^\top Vx\le\mathbf1^\top x=1$, and $w>0$ forces $u_i(x)=u_i$ for all $i$. Thus $w_iu_i(x)=d_i$ for all $i$ and $V^\top w\le\mathbf1$. For every $y\in\Delta_m$, concavity of the logarithm gives
\[
 \sum_{i\in N}d_i\log u_i(y)-\sum_{i\in N}d_i\log u_i(x)\le\sum_{i\in N}d_i\frac{u_i(y)-u_i(x)}{u_i(x)}=w^\top Vy-1\le\mathbf1^\top y-1=0,
\]
so $x$ is a Nash allocation for the shares $d$. Both Nash optimality and the PF value are invariant under the row scaling of $V$. The padded instance has $\hat n>h$, so its constant satisfies $\Lambda^{-7}\le2^{-h}\le\varepsilon/2$, and \Cref{lem:drift} gives $|d_i/\beta_i-1|\le\varepsilon/2$. Since $\beta_i/u_i(x)=(\beta_i/d_i)w_i$,
\[
 P(x)=\max_{1\le j\le m}\sum_{i\in N}\frac{\beta_i}{d_i}w_iv_{ij}\le\max_{i\in N}\frac{\beta_i}{d_i}\le\frac1{1-\varepsilon/2}\le1+\varepsilon,
\]
where the last inequality uses $\varepsilon\le1$. The padded instance has $m+h$ projects, and its encoding length exceeds that of the original instance by at most $h$ times the encoding length of a column, so the operation count and bit bounds above give the stated complexity. For $\varepsilon=1$ we add a single column, which gives the first statement.
\end{proof}

\section{Verifying Core Membership}\label{sec:hardness}

\citet{MMT25} show that deciding membership in the weak core, which they call the core, is coNP-complete; the proof appears in the full version of their paper \citep{MMT26}. A small increase in the value of the project funded by the proposed allocation transfers their result to the core, and the numbers in the reduction show that the hardness is strong.

\HardnessTheorem*

\begin{proof}
Given a coalition $S$, a linear program decides whether $S$ blocks $x$: maximize $\sum_{i\in S}(u_i(y)-u_i(x))$ over $y\in\mathbb R^m_{\ge0}$ with $\mathbf1^\top y\le\beta(S)$ and $u_i(y)\ge u_i(x)$ for all $i\in S$. The coalition blocks if and only if this program is feasible and its optimum is positive. A blocking coalition is therefore a certificate of non-membership that can be checked in polynomial time, and membership is in $\mathrm{coNP}$.

For hardness, we use the reduction of \citet{MMT26} from three-dimensional matching. Let $k\ge2$ be the size of each of the three vertex classes and $t$ the number of triples. Instances with $t<k$ have no perfect matching, so we may assume $t\ge k$, as \citet{MMT26} do. Duplicating a triple preserves the existence of a perfect matching, and \citet{MMT26} duplicate triples until $\frac1{4k}\bigl(1-\frac1{2(k-1)(4k-1)}\bigr)>\frac1{3k+t}$. We duplicate triples until $t\ge2k$, which implies this inequality, since $1-\frac1{2(k-1)(4k-1)}\ge\frac{13}{14}$ and $\frac{13}{14}\cdot\frac1{4k}>\frac1{5k}\ge\frac1{3k+t}$. The reduction has one voter for each vertex and one for each triple, each with budget one, so there are $n=3k+t$ voters. The proposed allocation spends all $n$ units of the total budget on a project~$0$ that every voter values at $1/n$ per unit, so every voter has utility one. We use two properties established by \citet{MMT26}. First, a perfect matching yields a deviation by the coalition of all vertex voters and the triple voters of the matching that spends nothing on project~$0$ and raises the utility of each member by at least $1/(2k(4k-1))$. Second, in any coalition whose members all gain strictly over the proposed allocation, the triples of its triple voters form a perfect matching.

Increase the value of project~$0$ to $(1+\eta)/n$ for every voter, where $\eta=1/(4k(4k-1))$, and keep the proposed allocation, under which every voter now has utility $1+\eta$. The matching deviation still raises the utility of each member strictly, since $1/(2k(4k-1))=2\eta>\eta$. Conversely, suppose that a coalition $S$ blocks the proposed allocation after the increase with a deviation that spends $y_0$ units on project~$0$. Then $y_0<n$, since otherwise $S=N$ and the deviation coincides with the proposed allocation, which gives no voter a strict gain. Returning to the original values lowers each member's utility under the deviation by $\eta y_0/n$ and under the proposed allocation by $\eta$, so it raises her gain by $\eta(1-y_0/n)>0$. Every member of $S$ therefore gains strictly at the original values, and the instance has a perfect matching. The same argument shows that the proposed allocation is Pareto efficient: a Pareto improvement would be a block by the grand coalition, which would give every voter a strict gain at the original values, but the $t>k$ triples of all triple voters cannot form a perfect matching.

All values in the construction have a constant number of distinct denominators, each bounded by a polynomial in $k+t$, and the perturbation preserves this property. Normalizing the budgets and clearing the denominators of each voter's values gives integer values bounded by a polynomial in $k+t$. Since three-dimensional matching has no numerical data, core membership is $\mathrm{coNP}$-hard even when all numbers are encoded in unary, that is, strongly $\mathrm{coNP}$-hard.
\end{proof}

\section{Open Questions}\label{sec:open}

The constants in the proof of \Cref{thm:strong} are far too large for a practical implementation, and the algorithm interleaves many layers of linear and convex quadratic programming with basis reduction and rounding. Is there a strongly polynomial algorithm with moderate constants, for example one that solves a polynomial number of linear programs over the original data?

\FloatBarrier
\bibliography{rational-core-polytime}

\end{document}